\documentclass[preprint,11pt,number,sort&compress]{elsarticle}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,booktabs,enumitem,tikz}
\usepackage{geometry}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Saturation numbers and eventual periods of cycles of lengths eight to fourteen},pdfauthor={Xuanyu Cao}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\DeclareMathOperator{\sat}{sat}
\DeclareMathOperator{\dist}{dist}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\lead}[1]{\par\smallskip\noindent\textbf{#1.}\enspace}
\newcommand{\proc}[1]{\textsc{#1}}
\newcommand{\Yes}{\textbf{true}}
\newcommand{\No}{\textbf{false}}
\newcommand{\RET}{\textbf{return}\ }
\newcommand{\Req}{\textbf{require}\ }
\newcommand{\For}{\textbf{for}\ }
\newcommand{\If}{\textbf{if}\ }
\newcommand{\Else}{\textbf{else}\ }

\newcommand{\skipit}{\textbf{continue}}
\newcommand{\codehead}[1]{\par\smallskip\noindent\textbf{#1}\par\nobreak}
\newcounter{algblock}
\newcounter{linealg}[algblock]

\newenvironment{steps}{\par\smallskip\begingroup\fontsize{10.5}{13.8}\selectfont\stepcounter{algblock}\setlength{\parindent}{0pt}\setlength{\parskip}{0pt}}{\par\endgroup\smallskip}
\newcommand{\step}[2]{\par\refstepcounter{linealg}\hangindent=\dimexpr3em+#1em\relax\hangafter=1\noindent\makebox[1.65em][r]{\scriptsize\itshape\thelinealg}\hspace{.8em}\hspace{#1em}#2}
\setlist{topsep=4pt,itemsep=2pt,parsep=0pt,leftmargin=*}
\begin{document}
\begin{frontmatter}
\title{Saturation numbers and eventual periods of cycles of lengths eight to fourteen}
\author{Xuanyu Cao}
\ead{2025112111@mails.ccnu.edu.cn}
\address{School of Mathematics and Statistics, Central China Normal University, Wuhan, China}

\begin{abstract}
A graph is $C_k$-saturated if it contains no cycle of length $k$ but adding any missing edge creates one. Let $\mathrm{sat}(n,C_k)$ denote the minimum number of edges in a $C_k$-saturated graph on $n$ vertices. For every fixed $8\leq k\leq 14$, we prove that $\mathrm{sat}(n,C_k)=\frac{k-3}{k-4}n+O(1)$. More precisely, we establish the recurrence $\mathrm{sat}(n+k-4,C_k)=\mathrm{sat}(n,C_k)+k-3$ for all sufficiently large $n$. Moreover, the sequence $\mathrm{sat}(n,C_k)-\frac{k-3}{k-4}n$ is eventually periodic with least period $k-4$. Together with the earlier results for $k\geq 12$, this establishes all three conclusions for every fixed $k\geq 8$. Our proof combines a structural reduction with a computer-assisted local allocation argument. The appendices contain all seven integer certificates and complete pseudocode for verifying them.
\end{abstract}
\end{frontmatter}
\section{Introduction and reduction to a strict density bound}\label{sec:intro}

All graphs are finite, simple and undirected. A cycle may have chords. A graph $G$ is \emph{$C_k$-saturated} if it contains no $C_k$ and every pair of distinct nonadjacent vertices is joined by a simple path of length $k-1$. We call such a path a \emph{witness}. Under the assumption that $G$ is $C_k$-free, the second condition is equivalent to requiring that adding any missing edge creates a $C_k$. Indeed, a new cycle must use the added edge. Lengths count edges, and all paths in graphs are simple unless otherwise specified. Write $\sat(n,C_k)$ for the minimum number of edges in a $C_k$-saturated graph on $n$ vertices. Such graphs exist for every $n$, by taking an inclusion-maximal $C_k$-free subgraph of $K_n$.

Adding a path of length $k-3$ between two existing vertices costs $k-3$ edges and introduces $k-4$ vertices. In the construction of F\"uredi and Kim~\cite{FK}, this operation can be repeated indefinitely. They conjectured that $\sat(n,C_k)=(k-3)n/(k-4)+O(k^2)$ for all sufficiently large $k$. For each fixed even $k\ge28$, Mohammadian, Poursoltani and Tayfeh-Rezaie~\cite[Theorem~1.3]{MPT} obtained the corresponding estimate with bounded additive error. The earlier preprint~\cite{CW} establishes the uniform estimate for $k\ge12$ and the eventual recurrence for each fixed $k$ in that range.

Here we give a single computer-assisted proof for $8\le k\le14$. This extends the recurrence to $k=8,9,10,11$ and gives a different proof for $k=12,13,14$. We establish a quantitative density gap for graphs in which a certain deletion is impossible. Only a local inequality requires computation.

Throughout, put
\[
 8\le k\le14,\qquad D=k-4,\quad q=k-3=D+1,\quad h=\lfloor(k-1)/2\rfloor .
\]
\newpage
\begin{theorem}\label{th:main}
For each such $k$ there are integers $M=M_k$ and $c_0,\ldots,c_{D-1}$ such that, for every integer $n>M$,
\[
 \sat(n,C_k)=\frac{qn+c_{n\bmod D}}{D},
 \qquad \sat(n+D,C_k)=\sat(n,C_k)+q .
\]
Consequently $\sat(n,C_k)=qn/D+O(1)$, and the sequence $\sat(n,C_k)-qn/D$ has least eventual period $D$.
\end{theorem}

\begin{center}\small
\begin{tabular*}{.95\linewidth}{@{\extracolsep{\fill}}lrrrrrrr@{}}
\toprule
Cycle length $k$ & 8 & 9 & 10 & 11 & 12 & 13 & 14\\
\midrule
Coefficient of $n$ & $5/4$ & $6/5$ & $7/6$ & $8/7$ & $9/8$ & $10/9$ & $11/10$\\
Least eventual period & 4 & 5 & 6 & 7 & 8 & 9 & 10\\
Increase per period & 5 & 6 & 7 & 8 & 9 & 10 & 11\\
\bottomrule
\end{tabular*}
\end{center}

For a graph of order $n$ and size $e$ set $\Phi(G)=De-qn$. A path is \emph{pure} if all its internal vertices have degree two in $G$. We call $G$ \emph{reduced} if it has no four internally vertex-disjoint pure paths of length $q$ with the same two ends.

\begin{theorem}\label{th:gap}
With $N=N_k$ as defined in Section~\ref{sec:roots}, every reduced $C_k$-saturated graph $G$ of order $n\ge N$ satisfies
\[
                         \Phi(G)\ge \frac{n}{20000k}.
\]
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{th:main} assuming Theorem~\ref{th:gap}]
Given four paths as above, delete the internal vertices of one. No forbidden cycle is created. A witness between surviving vertices that uses the deleted interior traverses the entire path, since all its internal vertices have degree two. The remaining $(k-1)-q=2$ edges extend this subpath by just two vertices, so the witness meets the interiors of at most two of the other three paths. Replacing the deleted path by an untouched one preserves simplicity.

Conversely, given three such paths, add a fourth with fresh internal vertices. A new $C_k$ would traverse the added path and, since $2q>k$, avoid the interiors of the other three. Substituting any of those three for the added path would give a $C_k$ in the old graph. Any pair of nonadjacent vertices in the enlarged graph meets at most two path interiors. An automorphism permuting the paths takes the pair into the old graph. Apply the inverse automorphism to a witness there. Both operations preserve $\Phi$, since the changes in order and size are $D$ and $q$ in absolute value.

Take $K=D\binom D2$ and $M=\max\{N,20000kK,2k\}$. Section~\ref{sec:upper} gives $\Phi<K$ for a minimum-size saturated graph of order $n>M$. By Theorem~\ref{th:gap} it admits a deletion. Repeating until the graph is reduced leaves at most $M$ vertices and the three paths retained at the last deletion.

For each residue $i$ let $c_i$ be the minimum of $\Phi$ over reduced $C_k$-saturated graphs of order at most $M$ congruent to $i$ modulo $D$ with at least three such paths. Starting above $M$ in each class shows that the finite minimum exists and bounds the potential of an extremal graph from below. Adding paths to a minimiser attains the bound at every order above $M$ in the class. This proves the formula and the recurrence. Any positive integral eventual period $p$ of the error makes $qp/D$ an integer. Since $\gcd(q,D)=1$, we have $D\mid p$.
\end{proof}

\section{Choosing roots and controlling exceptional neighbourhoods}\label{sec:roots}

We now prove Theorem~\ref{th:gap}. If $e>2n$, then $\Phi>(k-5)n$, so suppose $e\le2n$. The witness condition implies connectivity and diameter at most $k-1$. Put
\[
 U=500,\qquad \eta=\frac{1}{80k^2U},\qquad \lambda=5(1+k2^{k-2}).
\]
We need few roots and a bound on the influence of exceptional vertices after deleting the roots. The threshold below is chosen before the exceptional set is known. The distance to the empty set, or between disconnected vertices, is infinite.

\begin{lemma}\label{lem:threshold}
For integers $b\ge0$, $L\ge4$ and real $\zeta>0$, there is an integer $F_b(L,\zeta)$ depending only on these parameters and $\lambda$ such that one can choose an integer $L\le T\le F_b(L,\zeta)$ with the following property. In
\[
 H_T=G-\{v:\deg_G(v)\ge T\},
\]
the closed $b$-neighbourhood of every set of at most $\lambda n/T$ vertices has at most $\zeta n$ vertices.
\end{lemma}
\begin{proof}
Take $T=F_0(L,\zeta)=\max\{L,\lceil\lambda/\zeta\rceil\}$ when $b=0$. For $b>0$ define
\[
 m=\lfloor10/\zeta\rfloor+1,\quad a_1=L,\quad
 a_{i+1}=F_{b-1}(a_i,\zeta/(2a_i))+1,\quad F_b(L,\zeta)=a_{m+1}.
\]
Since $\sum_v(1+\deg_G v)\le5n$ and $m\zeta/2>5$, some interval $[a_i,a_{i+1})$ contributes less than $\zeta n/2$ to this sum. Induction supplies $T$ in this interval such that every allowed initial set has closed $(b-1)$-neighbourhood of size at most $\zeta n/(2a_i)$ in $H_T$. In the next step, each vertex of original degree below $a_i$ contributes at most $a_i$ vertices including itself. All other vertices in this neighbourhood have degrees in the chosen interval. The two contributions total at most $\zeta n$.
\end{proof}

\lead{Initial roots}
Define
\[
 F=F_{3k}(\lceil5/\eta\rceil,\eta),\qquad B(t)=3(t+1)^k2^{2t^h},\qquad N=FB(F).
\]
Assume $n\ge N$ and take $T$ from Lemma~\ref{lem:threshold} with these parameters. First select every vertex of degree at least $T$ as a root. If some vertex is farther than $h$ from these roots, choose one such vertex $z$ and add as roots all nonleaves in the closed ball of radius $r_0=k-1-h$ about $z$. Since $r_0\le h+1$, all vertices strictly inside the ball have degree below $T$. Thus at most $(T+1)^k$ roots are added, regardless of the degrees on its boundary. For a vertex outside the ball, a shortest path to $z$ meets the boundary at an internal vertex at distance at most $k-1-r_0=h$ from its starting point. Every leaf in the ball has its neighbour there, even if $z$ itself is a leaf. Hence the maximum distance to the current root set is at most $h$. We call this distance the \emph{depth}.

\lead{An extra condition for odd cycles}
Suppose $k=2h+1$. An edge is bad if both ends have depth $h$ and their sets of nearest roots are disjoint. Neither end is a leaf, since each also has a neighbour at depth $h-1$. Each end has at most $T^h$ nearest roots, as only vertices of degree below $T$ occur before the last vertex of a shortest path to a root.

In the graph with the current roots removed, take a maximal family of bad edges such that endpoints of different edges are at distance greater than $2h$. For any two endpoints on different chosen edges there is a path in $G$ of length at most $2h$. It meets a root. Its two portions up to the first and last roots have length at least $h$ each. Thus these roots coincide and are nearest to both endpoints.

Independently colour the roots red or blue with equal probability. For each chosen edge prescribe red for all nearest roots of one end and blue for all nearest roots of the other. Disjointness for that edge gives probability at least $2^{-2T^h}$. The events for different edges are mutually exclusive, by comparing a red end of one with a blue end of the other. This is a two-colour version of the set-pairs argument of Bollob\'as~\cite{Bollobas}. At most $2^{2T^h}$ edges were chosen.

By maximality both ends of every bad edge lie within $2h+1=k$ steps of a chosen endpoint in the graph without roots. Add all bad-edge endpoints to the roots. Including the preceding ball, the number of additional roots is at most
\[
 (1+2\cdot2^{2T^h})(T+1)^k\le B(T).
\]
Depths can only decrease. An edge still at depth $h$ at both ends was previously at that depth and was not bad. Its former common nearest root is still nearest. Two shortest paths to this root meeting only there would form a $C_k$ with the edge. At an intersection of positive depth we can take the same suffix on both paths. We have proved that the two ends have shortest paths to the roots \emph{through the same vertex at depth one}.

Write $R$ for the final root set, $d$ for depth and $H=G-R$. In either parity $R$ is nonempty and contains no leaf. The degree sum is at most $4n$, so the initial degree threshold accounts for at most $4n/T$ roots. Since $TB(T)\le FB(F)\le n$,
\[
 |R|\le4n/T+B(T)\le5n/T\le\eta n.
\]
As $H$ is an induced subgraph of $H_T$, the neighbourhood bound of Lemma~\ref{lem:threshold} remains valid in $H$.

\section{Chains and the potential}\label{sec:chains}

\lead{Leaves}
Call a vertex adjacent to a leaf a \emph{support}. Each support $s$ has just one leaf $f$ and degree at least three. Otherwise two leaves at $s$, or $f$ and the other neighbour of a degree-two $s$, would have only a path of length two between them. Here we use connectivity and $n>2$.

If $svz$ is a two-edge path, removing the first edge of an $f,z$ witness gives an $s,z$ path of length $k-2$. It must contain $v$, since otherwise it closes a $C_k$ with $svz$. If $v$ has degree two or is a support of degree three, choose as $z$ its nonleaf neighbour other than $s$. Such a choice exists by the preceding observation. The path at $v$ must then use $vs$ and $vz$, forcing its entire length to be two. Thus every nonleaf neighbour of a support has degree at least three, and adjacent supports both have degree at least four. See also~\cite{Barefoot,MPT}.

\lead{Decomposition}
Temporarily remove all leaves. Each support has degree at least three in $G$ and loses exactly one edge. Thus the remaining graph has minimum degree at least two. Call the roots and all vertices of degree at least three in this graph \emph{junctions}, and let $J$ be their set. Every other remaining vertex has degree two. The remaining graph is connected and contains a root, so it has no component consisting solely of nonjunctions. Following the degree-two vertices partitions its edges uniquely into chains between junctions. We allow parallel chains and closed chains returning to their initial junction. Distinct chains have disjoint interiors.

A support inside a chain originally had degree three, and its two nonleaf neighbours are junctions. This chain has length two and receives label $\ell=-2$. All other chains have label equal to their length and have internal vertices of degree two in $G$. If a junction has a leaf, all its incident chains have length one.

\lead{Depth constraints}
Consider a nonclosed chain with end depths $i,j$ and length $t=|\ell|$. Its vertex at position $a$ from the first end has depth $\min(i+a,j+t-a)$, for $0\le a\le t$. Indeed, the interior has no root and a path from it to a root must leave by an end. Conversely, going via either end gives an upper bound. The formula at the ends and its maximum $\lfloor(i+j+t)/2\rfloor$, together with the depth of the leaf for label $-2$, give
\begin{equation}\label{eq:layer}
 |i-j|\le t,\qquad i+j+t\le2h+1,\qquad
 \ell=-2\ \Longrightarrow\ \min(i,j)+2\le h .
\end{equation}
For odd $k$ and $i+j+t=k$, positions $h-i$ and $h-i+1$ both have depth $h$. The first can reach a root in $h$ steps only via the first end, since the other direction needs at least $h+1$ steps. The second is forced in the opposite direction. If one end is a root, the depth-one vertex on that side is internal to the chain and cannot occur on a descending path from the other side. If $i=j=1$, the two depth-one vertices are the distinct ends. Both cases contradict the common depth-one vertex proved in Section~\ref{sec:roots}.

In particular, every nonclosed chain has length at most $k-1$. For even $k$ this follows from~\eqref{eq:layer}. For odd $k$, the only larger value, $t=k$, would force $i=j=0$, a case of $i+j+t=k$ excluded in the preceding paragraph. With both ends nonroots, $t\le q$ for even $k$, and for odd $k$ the only remaining possibility $t=k-2$ would have $i=j=1$, already excluded.

On a closed chain of length $t$ the largest depth is the junction depth plus $\lfloor t/2\rfloor$. Hence $t\le2h+1\le k$. Length $k$ is forbidden. For $4\le t<k$ the junction and the vertex two steps along the chain are nonadjacent, and the only paths between them have lengths $2$ and $t-2$. Thus closed chains are triangles.

Every nonroot junction has at least two nonclosed chains. With none it cannot reach a root. With just one it has a closed triangle, since its remaining degree is at least three. An internal vertex of that triangle and the first vertex after the junction on the unique nonclosed chain are nonadjacent. A path between them must go through the junction and then use the unique exit edge, so it has length two or three, a contradiction.

\lead{Accounting}
Let $b_v$ indicate whether junction $v$ has a leaf, and put $c_\ell=q-|\ell|-\ind_{\ell<0}$. Call $c_\ell$ the capacity. Removing leaves and suppressing chain interiors preserve $e-n$. The resulting multigraph has one edge per chain, counting a loop once. Each chain accounts for $|\ell|-1+\ind_{\ell<0}$ vertices in addition to its ends, including any leaf on its interior. Consequently
\begin{equation}\label{eq:account}
 \Phi=D(e-n)-n=\sum_{\text{chains }P} c_{\ell(P)}-\sum_{v\in J}(q+b_v).
\end{equation}

\lead{Nonpositive capacities}
A chain of negative capacity has a root end and length $k-2$ or $k-1$. In particular the negative \emph{label} $-2$ has positive capacity $q-3$. Consider two distinct nonclosed pure chains of lengths $s,t\ge q$ with common end $v$ and other ends $u,w$, possibly equal. Test the internal vertices one and two steps from $v$ on the respective chains. They are nonadjacent. From either vertex a witness must follow its chain to an end. Using both near ends gives only three edges. Subtracting the two forced lengths from $k-1$ gives the following possibilities.
\begin{center}
\begin{tabular}{@{}lccc@{}}
\toprule
Choice of ends & Forced lengths & Middle endpoints & Middle length\\
\midrule
Both far & $s-1,\ t-2$ & $u,w$ & $k+2-s-t$\\
First far, second near & $s-1,\ 2$ & $u,v$ & $k-2-s$\\
First near, second far & $1,\ t-2$ & $v,w$ & $k-t$\\
\bottomrule
\end{tabular}
\end{center}
In the last row the middle portion cannot enter the interior of the second chain. Its degree-two vertices would force a repeated vertex or a premature visit to the terminal vertex of the witness. Thus the middle portion closes a forbidden cycle with that chain. If $s,t\ge k-2$, the first row gives a negative length and the second a nonpositive length with $u\ne v$. Negative chains therefore form a matching, so their total loss is at most $2|R|$.

When $s=t=q$, the first row gives $8-k$, possible only if $k=8$ and $u=w$, with a zero-length middle portion. In this exceptional case test the vertices two and three steps from $v$. Both near ends give five edges, fewer than seven. Both far ends require a positive two-edge return to the same vertex, and the other two middle lengths are unchanged. Thus the second row always forces a direct edge $uv$. Interchanging the chains also gives $vw$. By reduction, at most three zero-capacity chains have the same ends as any given edge. If there are $p$ positive-capacity chains, at most $3p$ zero-capacity chains have a parallel direct edge, and the other zero-capacity chains form a matching.

\section{Representatives and local allocation}\label{sec:rep}

For $r\in R$ and $x\notin R$ put
\[
\begin{aligned}
 a_r(x)&=\min\{k,\dist_{G-r}(x,R\setminus\{r\})\},\\
 P_r(x)&=\{t\in\{1,\ldots,k-2\}: \text{there is an $x,r$ path of length $t$ in $G$}\}.
\end{aligned}
\]
For each root choose one nonroot representative for each pair $(a_r,P_r)$ that occurs. Put all representatives and the nonroot ends of all negative-capacity chains into $Z$. There are at most $k$ choices for the first entry and $2^{k-2}$ for the second. The matching bound gives
\[
 |Z|\le(k2^{k-2}+1)|R|\le\lambda n/T.
\]
A nonroot junction is \emph{good} if its distance from $Z$ in $H$ is greater than $3k$. By Lemma~\ref{lem:threshold} at most $\eta n$ vertices of $H$ are within $3k$ of $Z$. Including the roots, at most $2\eta n$ junctions are not good.

\begin{lemma}[Comparison at one root]\label{lem:cross}
Suppose $y$ is within distance $2q$ of a good junction in $H$. For every nonroot $x$ and every $r\in R$,
\begin{equation}\label{eq:cross}
 a_r(x)+a_r(y)\ge k\quad\Longrightarrow\quad k-1\in P_r(x)+P_r(y).
\end{equation}
The sum is a sum of sets of integers. We allow $x=y$ and do not require the two paths to be internally disjoint.
\end{lemma}

\begin{proof}
Fix $r$ and replace $x$ by its representative $x'$ at $r$. Since $x'\in Z$, we have $\dist_H(x',y)>3k-2q=k+6$. Thus $x'$ and $y$ are distinct and nonadjacent in $G$, and any witness between them meets a root. If it avoids $r$, the two portions from the ends to the first and last roots are edge-disjoint, even when the two roots coincide. Their lengths sum to at least $a_r(x')+a_r(y)\ge k$, a contradiction. Splitting at $r$ gives two lengths between $1$ and $k-2$. Now use $P_r(x')=P_r(x)$. This last substitution preserves lengths only.
\end{proof}

\lead{Choices at a junction}
An incidence of a nonclosed chain at a junction $v$ is an \emph{arm}, recorded as $(\ell,j)$ where $j$ is the opposite depth. At every good junction choose the first four arms in increasing order of $|\ell|+j$, or all arms if fewer than four are available. Break ties arbitrarily and fix the choices. The minimum score is $d(v)$, since a shortest path to a root begins with an entire nonclosed chain. If there are just two arms, choose also one closed triangle. Call a chain \emph{used} if chosen at least once. A good junction chooses at most four chains, and every used chain has nonnegative capacity since the nonroot ends of negative chains lie in $Z$.

\begin{lemma}[Local allocation]\label{lem:local}
The capacities of the used chains can be allocated to the good junctions choosing them so that every such junction $v$ receives at least $q+b_v+1/U$ and no chain pays more than its capacity.
\end{lemma}

\begin{proof}[Proof of Theorem~\ref{th:gap} assuming Lemma~\ref{lem:local}]
Let $z=|J|$, let $b_0$ count the junctions that are not good and let $u$ be the number of unused positive chains. Then $p\le4z+u$. By Section~\ref{sec:chains} the total number of chains is at most $4p+2z$, using a loose upper bound for the two matchings. Each chain contributes at most $k$ vertices apart from its ends, including any leaf on its interior. Thus
\[
 n\le2z+k(4p+2z)\le(18k+2)z+4ku\le20k(z+u).
\]
Each unused positive chain contributes at least one unit. Using~\eqref{eq:account} and the bounds on $b_0$ and $|R|$, we get
\[
\begin{aligned}
 \Phi&\ge(z-b_0)/U+u-(q+1)b_0-2|R|\\
 &\ge n/(20kU)-2(q+2+1/U)\eta n\\
 &\ge n/(20kU)-2k\eta n=n/(40kU)=n/(20000k),
\end{aligned}
\]
where the second inequality uses $u\ge u/U$ and $z+u\ge n/(20k)$, and the last uses $q+2+1/U<k$.
\end{proof}

In particular, reducing a saturated graph with $\Phi\le s$, $s\ge0$, leaves at most $\max\{N,20000ks\}$ vertices. Put $C_1=\max_{8\le k\le14} qM_k/D$. Then for all seven lengths and every $n\ge1$,
\[
 \frac qD n-C_1\le\sat(n,C_k)<\frac qD n+2k^2 .
\]
For the lower bound use $e\ge0$ at small orders and $c_i\ge-qM_k$ otherwise. For the upper bound use Section~\ref{sec:upper} when $n\ge2k-5$ and $\binom n2<2k^2$ otherwise. The finite minimum in Section~\ref{sec:intro} does not evaluate the constants $c_i$ or give the earliest onset of the recurrence.

\section{Local configurations and the representation of paths}\label{sec:patterns}

We prove Lemma~\ref{lem:local} in this section and the next. The allocation will depend on a junction's chosen arms and on the types of the good junctions choosing the same chains. We first describe the finite information available at these vertices. The direction of the reduction is important. We must retain every configuration that can occur, even at the cost of retaining some that cannot.

\subsection{Types and prescribed links}

The type of a good junction is $A=(i,b,E)$, where $i$ is its depth, $b$ is its leaf indicator and $E$ is the multiset of chosen arms. Enumerate
\[
 1\le i\le h,\quad b\in\{0,1\},\quad 2\le |E|\le4,\quad
 \min_{(\ell,j)\in E}(|\ell|+j)=i .
\]
Each arm has $\ell\in\{-2,1,\ldots,q\}$ and $0\le j\le h$, and satisfies~\eqref{eq:layer} and the odd-cycle exclusions that follow it. The label bound follows from nonnegative capacity. When $|E|=2$ we require $i<h$ and $b=0$, since the chosen triangle has its other vertices at depth $i+1$ and a support has only chains of length one. If $b=1$, require $i<h$ and all labels equal to one.

For a check on enumeration, fix $i,b$ and an admissible number $m$ of arms. If there are $a$ available arm records, $p$ of which have score $i$, the number of types is
\[
 \binom{a+m-1}{m}-\binom{a-p+m-1}{m}.
\]
Indeed, the subtracted multisets have no arm starting a shortest path to a root.

Specify the type of an initial good junction, called the centre. A \emph{prescribed link} specifies a chain chosen both by this centre and by another good junction, recording its label and the type at the other end. We prescribe at most four distinct chains. Their other ends, also called centres, need not be distinct. Every centre retains its full type, including choices outside the prescribed links.

\subsection{Reconstructing the displayed graph}

For each list of prescribed links construct all possible displayed graphs $Q$ as follows.
\begin{enumerate}[label=(\roman*)]
\item Partition the far-end positions of the links according to equality of the corresponding vertices. Each block must have a common type, but distinct blocks may have the same type. Make one new centre per block. Remove an arm record at each end of every prescribed chain, rejecting a partition if a required multiplicity is unavailable.
\item Take an unprocessed record $(\ell,j)$ at a centre $u$. Try every endpoint $v\ne u$ of depth $j$ in the following ways.
\begin{itemize}
\item If $v$ is a centre that also chooses the chain, remove one reverse record $(\ell,d(u))$ there.
\item If $v$ is a centre that does not choose the chain, it must have chosen four arms. The score $|\ell|+d(u)$ at $v$ must be at least the fourth chosen score. Equality is allowed.
\item The endpoint can also be a previously introduced or a fresh \emph{boundary junction}. These are all displayed junctions other than the centres, including every displayed root. No other choices are prescribed at a boundary junction.
\end{itemize}
Continue until no records remain.
\item Expand every chain with fresh internal vertices at the depths in Section~\ref{sec:chains}. Supply the leaves specified by the labels and types and one triangle at each centre with two arms. Reject a repeated direct edge, a chain longer than one incident with a centre having a leaf, a depth greater than $h$, or a $C_k$ in $Q$. Parallel longer chains remain possible.
\end{enumerate}

To see coverage, start with an actual configuration and partition the prescribed endpoints by their identities. Then read the endpoint of each successive arm from the graph. If the chain was chosen at both centres, its first occurrence consumes both records. Copies of a record with the same label and opposite depth are interchangeable. If the other centre did not choose the chain, the weak score inequality necessarily holds. A junction outside the centres is introduced on its first visit and reused later. This produces a branch giving the actual configuration. Only the displayed edges are asserted to be present. In particular $Q$ need not be induced.

Every additional centre is reached from the initial one by a prescribed chain of length at most $q$, with no root on it. A further selected arm reaches any of its nonroot vertices within $q$ more steps. On a chain to a root we stop before that root. A leaf at the midpoint of a chain of label $-2$ is two steps from an end, and leaves and triangle vertices at centres are one step away. Thus every displayed nonroot is within $2q$ of the initial centre \emph{in $H$}. Lemma~\ref{lem:cross} applies to any two displayed nonroots.

\subsection{Recording a path}

The \emph{open} vertices are the boundary junctions and the centres with four chosen arms. For such vertices put
\[
 s(v)=
 \begin{cases}
 d(v),& v\text{ a boundary junction},\\
 \max_{(\ell,j)\in E_v}(|\ell|+j),& v\text{ a centre with four chosen arms}.
 \end{cases}
\]
Take a path in $G$ with displayed endpoints and cut it at \emph{every} visit to a displayed vertex. Retain an edge of $Q$ as a unit step. Record every other piece as a \emph{jump} with its actual length and its two endpoints. A jump has no displayed internal vertex. It can have length one, even between two displayed vertices, and consecutive jumps are allowed.

Internal chain vertices, displayed leaves and internal triangle vertices have no unknown exits. A centre with fewer than four arms has displayed all its nonclosed chains and its own leaf if present. An omitted closed triangle could only lead back to the same centre, which is impossible on a path with distinct displayed ends. Thus both ends $x,y$ of a jump are open. Its length $L$ satisfies
\begin{equation}\label{eq:jump}
 L\ge\max\{1,\ s(x)-d(y),\ s(y)-d(x)\}.
\end{equation}
Indeed, at a four-arm centre $x$ an unknown first edge must start an unchosen nonclosed chain. The jump must traverse this entire chain, since no interior vertex of an undisplayed chain is displayed, and an attached leaf cannot lead to $y$. If the chain has length $t$ and other end $w$, then
\[
 L\ge t+|d(w)-d(y)|\ge t+d(w)-d(y)\ge s(x)-d(y).
\]
At a boundary junction the depth difference suffices. Reverse the jump to obtain the other bound. Displayed edges are retained separately, regardless of the score bound for unchosen chains.

\lead{Complementary paths}
Enumerate routes made of displayed edges and jumps satisfying~\eqref{eq:jump}, with no repeated displayed vertex and total length at most $k-1$. An endpoint of a route may be any displayed vertex, including a leaf or an internal vertex of a chain. For any two junctions $u,v$ on the route, let $t$ be the length of the segment between them and $I$ the set of displayed vertices strictly inside that segment. For \emph{every} $u,v$ path $P$ in $Q$ of length $k-t$ require
\[
 I\cap\bigl(V(P)\setminus\{u,v\}\bigr)\ne\varnothing .
\]
If a true path failed this test, the segment would be internally disjoint from $P$, since its jump interiors contain no displayed vertices. The two paths would form a $C_k$, even if it had chords. A single jump has $I=\varnothing$, so any complementary path rules it out. The test also applies across several jumps, as illustrated in Section~\ref{sec:examples}.

Every true path of length at most $k-1$ between displayed vertices therefore yields a retained route of the same length. We do not test whether hidden interiors of different jumps can be chosen disjointly. This relaxation can only admit extra routes.

\section{Verification of the local inequality}\label{sec:verify}

\subsection{Three necessary conditions}

For each completion of a prescribed configuration apply the following tests. A single failure excludes that completion.

\lead{Witnesses for nonedges}
If two distinct displayed vertices have neither a displayed edge nor a permitted jump of length one between them, they cannot be adjacent in the actual graph. Require a retained route of length exactly $k-1$ between them. We may omit pairs of boundary junctions, which weakens the test.

\lead{Common descent for odd $k$}
Process displayed vertices of positive depth in increasing order of depth. At depth one put $H_u=\{u\}$. At greater depth take the union of $H_v$ over displayed $v$ with $0<d(v)<d(u)$ reachable in one displayed edge or a permitted single jump of length $d(u)-d(v)$. If $u$ is open, also insert a common symbol $\ast$ for an undisplayed depth-one vertex.

A shortest path to the roots decreases depth by one at every step. Thus the length between consecutive recorded vertices is their depth difference. If the depth-one vertex is displayed, it is propagated back along the recorded path. Otherwise the last displayed vertex before reaching it is open and has depth greater than one, so $\ast$ is propagated back. Identifying all hidden depth-one vertices with one symbol cannot destroy a real intersection. Require $H_u\ne\varnothing$ at every positive depth and $H_u\cap H_v\ne\varnothing$ on every edge $uv$ of $Q$ with $d(u)=d(v)=h$.

\lead{Comparison at a displayed root}
For every displayed root $r$ and displayed nonroot $x$ compute
\[
 A_r(x)=\min\Bigl(\{k\}\cup
 \{\dist_{Q-r}(x,v)+s(v):v\ne r\text{ open}\}\Bigr).
\]
We claim that $A_r(x)\le a_r(x)$. This is immediate if $a_r(x)=k$. Otherwise take a shortest path from $x$ to another root in $G-r$. If it lies in $Q$, its terminal root is open with $s=0$. In the remaining case take the vertex $v$ immediately before the \emph{first undisplayed edge}, even if the other endpoint of that edge is displayed. The prefix lies in $Q-r$ and has length at least $\dist_{Q-r}(x,v)$. The vertex $v$ is open. At a boundary junction the remaining length is at least $d(v)$. At a four-arm centre the path first traverses a whole unchosen chain and then has to reach a root from its far end. This costs at least the score of the arm, hence at least $s(v)$. This proves the claim.

Let $\widehat P_r(x)$ consist of the retained route lengths from $x$ to $r$ between $1$ and $k-2$. We have $P_r(x)\subseteq\widehat P_r(x)$. By Lemma~\ref{lem:cross} require
\[
 A_r(x)+A_r(y)\ge k
 \quad\Longrightarrow\quad k-1\in\widehat P_r(x)+\widehat P_r(y)
\]
for all displayed nonroots $x,y$, \emph{including $x=y$}. Search for the two routes separately. The lower bounds restrict the premise, and the larger length sets relax the conclusion.

If an actual graph realises all prescribed links, coverage in Section~\ref{sec:patterns} supplies a completion, and the preceding arguments show that it passes all three tests. Hence failure of every completion certifies impossibility. A surviving completion need not be realisable, since different queries may use incompatible hidden parts of the graph.

\subsection{Prices and deductions}

All amounts in the certificates are integers in units of $1/U$. Write $\gamma_\ell=Uc_\ell$. A chain pays zero at an end that did not choose it. A chosen closed triangle pays $U(k-6)$ once. An arm ending at a root pays $\gamma_\ell$ in full, even if its displayed entry is zero. Otherwise use the default price $P(i,\ell,j)$, zero when absent. A \emph{special row} specifies a type and overrides all its nonroot prices, with equal prices for repeated arm records. The default array $P$ has three arguments and is distinct from the path-length sets $P_r$.

Only when both ends are good and both choose the chain can a deduction apply. An entry $(a,\ell,c,x)$ deducts $x$ at the end of special type $a$ when the other end has special type $c$. Look up the reverse direction separately, using zero for missing entries. For $a=c$ apply the rule once at each end. Parallel chains are treated separately.

\begin{proof}[Proof of Lemma~\ref{lem:local}]
Apply the verification in \ref{app:alg} to the seven tables in \ref{app:tables}. It checks that all special rows are generated types, repeated arms agree in price and every deduction is supported by matching records at the two ends and lies between one and the price at the paying end. Two failures are possible.

\emph{Excess payment by a chain.}
Every individual price lies in $[0,\gamma_\ell]$, so a chain chosen at only one end is safe. The sum for every pair of reverse records $(i,\ell,j),(j,\ell,i)$ is at most $\gamma_\ell$ whenever at least one price is the default. For two special rows whose combined payment after deductions would exceed $\gamma_\ell$, prescribe that single link and exclude all its completions.

\emph{Insufficient income at a junction.}
Subtract $U(q+b)$ from its initial income and call the integer balance $m$. If $m\le0$, exclude the type with no prescribed links. Otherwise, for each arm occurrence choose either no deduction or one row matching its label and opposite depth. The same deduction may occur on different arms. Retain each resulting multiset of links once. For a total deduction $z$, failure means $z\ge m$. Every failure contains an inclusion-minimal one, characterised by
\[
 z\ge m,\qquad z-x<m\quad\text{for every occurrence of a deduction }x.
\]
For each minimal failure try all sublists of one, two and then three links, stopping as soon as an impossible sublist is found. The verification fails if none is found. In particular it does not discard four-term failures in advance. If the whole list occurred, forgetting some requirements would leave a completion for the remaining links, with the full types and choices of the retained centres unchanged. Thus one impossible sublist suffices.

Table~\ref{tab:counts} gives the results. All single-centre failures, excessive payments and minimal overdrafts were excluded. It follows that the allocation respects every capacity and leaves a balance of at least one integer unit, or $1/U$ in the original units, at every good junction.
\end{proof}

\begin{table}[htbp]
\centering\small
\caption{Verification of the allocation. The three obstruction columns count insufficient types, overpaid pairs and minimal overdrafts. The final column counts calls to \proc{Test}.}\label{tab:counts}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrrrrr@{}}
\toprule
$k$ & Types & Special & Deductions & Single & Pair & Minimal & Calls\\
\midrule
\hyperref[cert:8]{8}  & 4\,250 & 27 & 4 & 411 & 62 & 2 & 1\,647\\
\hyperref[cert:9]{9}  &20\,385 &259 &115&1\,748&4\,178&141&34\,249\\
\hyperref[cert:10]{10} &23\,514 &18 &3 &667 &35 &1 &2\,028\\
\hyperref[cert:11]{11} &79\,684 &210&53&1\,865&2\,526&65&20\,250\\
\hyperref[cert:12]{12} &87\,943 &17&3&1\,019&32&1&2\,738\\
\hyperref[cert:13]{13} &248\,082 &205&69&2\,833&2\,429&87&21\,781\\
\hyperref[cert:14]{14} &266\,891 &17&3&1\,476&32&1&3\,669\\
\midrule
Total &730\,749&753&250&10\,019&9\,294&298&86\,362\\
\bottomrule
\end{tabular*}
\end{table}

\subsection{Checks on the finite verification}

Among the 298 minimal overdrafts there are 184 with two terms, 112 with three terms and two with four terms. For 273 of them a pair of links suffices, and for the other 25 a triple suffices. The two four-term lists occur at row 197 for $k=9$. Writing each link as (label, opposite row), the bold entries in each list already give an impossibility.
\[
\begin{aligned}
 &(1,78),\ \boldsymbol{(5,85)},\ \boldsymbol{(5,85)},\ (5,88),\\
 &\boldsymbol{(1,78)},\ \boldsymbol{(5,186)},\ (5,186),\ (5,197).
\end{aligned}
\]
For instance, row 197 has balance $2254+3\cdot298-3000=148$. The two lists deduct $88+4+4+55=151$ and $88+6+6+48=148$, respectively. Removing even the smallest deduction in either list leaves a total below $148$. The two copies of $(5,85)$ in the first line correspond to different chains. The possibility that their opposite ends coincide is included.

The obstruction counts are independent of search order. The last column records one implementation, with caching of ordered lists of prescribed links and early termination on a surviving completion. Several obstruction keys can use the same impossible sublist. A second implementation assigned all arm destinations before deciding how many reverse occurrences represented common chains. A third matched a subset of the arms first and partitioned the remaining anonymous ends by depth. It decomposed paths at the first junction from each end and searched between them using whole chains. All three gave the same $19\,611$ obstruction keys. The third agreed with the first on the truth value of each of the $86\,362$ calls to \proc{Test}. For the $19\,577$ distinct queries certified impossible by the first implementation, the sets of completions also agreed after identifying boundary names while retaining depths, centre indices and chain multiplicities.

The checks were run using integer arithmetic in CPython 3.11.9. OpenAI's Codex assisted in developing the independent implementation, comparing the sets of completions, and checking the tables recovered from the typeset manuscript. All pass or fail decisions use the explicit combinatorial tests above.

Only the finite computation in Lemma~\ref{lem:local} is needed for the proof. The prices serve as explicit certificates. Neither an optimisation procedure for finding them nor any particular implementation is needed to verify them.

\clearpage
\section{Three exclusions by hand}\label{sec:examples}

The examples below illustrate three different parts of the verification. In the diagrams, filled circles denote displayed vertices, squares denote roots and open circles denote leaves. The diagrams show the relevant chains and need not show all arms of every centre.

\subsection{A diagonal comparison for \texorpdfstring{$k=9$}{k = 9}}

Consider a good junction $x$ of depth two with arms $(-2,0),(-2,3),(-2,4)$. Every midpoint has a leaf. The prices in Table~\ref{cert:9} give $1500+727+299=2526$, short of the required $3001$. Write $r$ for the root end, $s$ for the midpoint next to it and $f$ for the leaf at $s$.

\begin{center}
\begin{tikzpicture}[x=1.1cm,y=.72cm,thick,
 pt/.style={circle,fill=black,inner sep=1.8pt},lf/.style={circle,draw,fill=white,inner sep=1.9pt},
 every label/.style={font=\small}]
 \draw (0,0)--(2.4,0)--(3.7,.95)--(5,.95) (2.4,0)--(3.7,-.95)--(5,-.95);
 \draw (1.2,0)--(1.2,1) (3.7,.95)--(3.7,1.9) (3.7,-.95)--(3.7,-1.9);
 \node[draw,fill=white,rectangle,inner sep=2.15pt,label=below:{$r$}] at (0,0){};
 \node[pt,label=below:{$s$}] at (1.2,0){}; \node[lf,label=right:{$f$}] at (1.2,1){};
 \node[pt,label=below:{$x$}] at (2.4,0){};
 \node[pt] at (3.7,.95){}; \node[lf] at (3.7,1.9){};
 \node[pt] at (3.7,-.95){}; \node[lf] at (3.7,-1.9){};
 \node[pt,label=right:{$w\ (d=4)$}] at (5,.95){};
 \node[pt,label=right:{$w'\ (d=3)$}] at (5,-.95){};
\end{tikzpicture}
\end{center}
A path from $f$ to a root either takes $fsr$ or begins $fsx$ and then follows a two-edge chain to $w$ or $w'$. In the latter case at least three further steps are needed. Thus $a_r(f)\ge7$ and $P_r(f)\subseteq\{2,7\}$. Lemma~\ref{lem:cross} with both arguments equal to $f$ requires $8\in P_r(f)+P_r(f)$, whereas the only possible sums are $4,9,14$. The witness in the proof of the lemma is between $f$ and its distant representative.

\subsection{Two neighbours at once for \texorpdfstring{$k=10$}{k = 10}}

Let $X,Y$ be rows 6 and 7 of Table~\ref{cert:10}, respectively. A junction of type $X$ is at depth one, has a leaf and is adjacent to a root and two depth-two vertices. A junction of type $Y$ is at depth two, with a direct edge to depth one and two five-edge pure chains to depth two.

\begin{center}
\begin{tikzpicture}[x=1.02cm,y=.84cm,thick,
 pt/.style={circle,fill=black,inner sep=1.8pt},lf/.style={circle,draw,fill=white,inner sep=1.9pt},
 every label/.style={font=\small}]
 \draw (0,0)--(2.7,0)--(3.7,1)--(7.7,1) (2.7,0)--(3.7,-1)--(7.7,-1) (1.35,0)--(1.35,-1);
 \draw (1.35,0)--(1.35,1);
 \node[draw,fill=white,rectangle,inner sep=2.15pt,label=below:{$r$}] at (0,0){};
 \node[pt,label=above left:{$x$}] at (1.35,0){};
 \node[lf,label=above:{$f$}] at (1.35,1){};
 \node[pt,label=below:{$y$}] at (1.35,-1){};
 \node[pt,label=below:{$u$}] at (2.7,0){};
 \node[pt,label=above:{$z$}] at (3.7,1){};
 \foreach \x in {4.7,5.7,6.7,7.7}{\node[pt] at (\x,1){};}
 \foreach \x in {3.7,4.7,5.7,6.7}{\node[pt] at (\x,-1){};}
 \node[pt,label=right:{$w$}] at (7.7,-1){};
 \node[font=\small] at (5.7,0) {$x:X,\quad u,w:Y$};
\end{tikzpicture}
\end{center}
At $u$ of type $Y$ the initial balance is $2504+2\cdot502-3500=8$. A direct neighbour of type $X$ costs five units, and a five-edge chain to a junction of type $Y$ costs two more. All three deductions together would cost nine. In fact the two links shown, the edge $xu$ and the five-edge chain from $u$ to $w$, are already incompatible.

Test $f$ against $z$, the first internal vertex of the other five-edge chain. By Section~\ref{sec:chains} there must be an eight-edge $x,z$ path through $u$. Of the three nonclosed chains at $u$ it must use at least one of $ux,uz$, and using both gives only two edges. If it begins with $xu$, it must traverse the lower chain and reach $z$ by going back four steps from the far end of the upper chain. This takes at least ten steps. If it ends with $uz$, it must first reach $w$, traverse five edges to $u$, and take the final step to $z$. Hence there must be a two-edge $x,w$ path avoiding $u$. Its middle vertex can only be $r$ or $y$, of depth zero or two. But the unique direct arm at $w$ goes to depth one. Even if $y=w$, an endpoint cannot serve as the middle vertex.

Each link separately has a completion passing the tests. With both links prescribed, all nine completions fail. This example also explains why fixed prices alone can be insufficient. In the original units let $X$ ask $p$ for each downward edge, and let $Y$ ask $a$ for its direct edge and $b$ for each five-edge arm. Positive balances require $6+2p>8$ and $a+2b>7$. Allowing a $Y,Y$ five-edge chain implies $b\le1$. Thus $p>1$ and $a>5$, contradicting $p+a\le6$ for an $X,Y$ edge. This obstruction concerns fixed prices retaining both kinds of link.

\clearpage
\subsection{Consecutive jumps for \texorpdfstring{$k=9$}{k = 9}}

A depth-one centre $x$ has arms $(-2,2),(1,0),(5,2)$, paying $2500+467+26=2993<3001$. Write the chains as $xsa$ with a leaf at $s$, $xr$, and $xp_1p_2p_3p_4b$. First let $a,b$ be distinct boundary junctions of depth two. The dashed arrows denote proposed jumps with their lengths.
\begin{center}
\begin{tikzpicture}[x=1.25cm,y=.91cm,thick,
 pt/.style={circle,fill=black,inner sep=1.8pt},lf/.style={circle,draw,fill=white,inner sep=2pt},
 every label/.style={font=\small}]
 \draw (-1.25,0)--(5,0) (0,0)--(0,1.6)--(2.5,1.6) (0,1.6)--(0,2.4);
 \draw[dashed,->] (5,.09) to[bend right=13] node[above right] {$1$} (2.59,1.6);
 \draw[dashed,->] (2.42,1.68) .. controls (1.9,3.6) and (-1.35,3.6) ..
   node[pos=.69,above left,inner sep=3pt] {$2$} (-1.25,.09);
 \node[draw,fill=white,rectangle,inner sep=2.2pt,label=below:{$r$}] at (-1.25,0){};
 \node[pt,label=below:{$x$}] at (0,0){};
 \node[pt,label=left:{$s$}] at (0,1.6){};
 \node[lf,label=right:{$f$}] at (0,2.4){};
 \node[pt,label=below:{$a$}] at (2.5,1.6){};
 \foreach \i in {1,2,3,4} {\node[pt,label=below:{$p_{\i}$}] at (\i,0){};}
 \node[pt,label=below:{$b$}] at (5,0){};
\end{tikzpicture}
\end{center}

In $Q-r$ the only exits are $a,b$, both of cost two. Hence
\[
 A_r(p_2)=\min(2+2+2,3+2)=5,\qquad
 A_r(p_3)=\min(3+2+2,2+2)=4 .
\]
Their sum is nine, so Lemma~\ref{lem:cross} requires $8\in P_r(p_2)+P_r(p_3)$. From $p_2$ via $x$ it takes three steps to $r$ or at least six via $a$. Via $b$ it takes at least five. From $p_3$ via $x$ it takes four steps or at least seven, and via $b$ at least four. Thus
\[
 P_r(p_2)\subseteq\{3,5,6,7\},\qquad P_r(p_3)\subseteq\{4,5,6,7\}.
\]
The only way to obtain eight is $3+5$. The five-edge path must start with $p_3p_4b$ and then take three steps to $r$.

Those steps cannot pass through $x$. The edge $bx$ would contradict the arm list at $x$. A two-edge path from $b$ to $x$ would have middle vertex $s,r$ or $p_1$. The neighbours of $s$ are fixed and $a\ne b$, the vertex $r$ would be reached too early, and $p_1$ has just the neighbours $x,p_2$. The three steps cannot enter the interior of the long chain either, since entering from $b$ repeats $p_4$ and entering from the other end requires $x$. They therefore close a $C_9$ with the six-edge path $bp_4p_3p_2p_1xr$.

In particular, a jump of length one from $b$ to $a$ followed by a jump of length two from $a$ to $r$ satisfies~\eqref{eq:jump} on each step. The corresponding displayed paths have lengths seven and three. Neither is complementary to its own jump. Together the jumps have length three and their only recorded internal vertex $a$ misses the displayed six-edge path. This is why the test must include segments spanning several jumps.

If $a=b$, test the nonadjacent pair $p_3,r$. An eight-edge witness starting with three steps to $x$ must continue along $xsb$ and take three steps to $r$. These three steps avoid $x,s$ and cannot enter the partially used long chain, so they again close a $C_9$ with the six-edge path. A witness starting with two steps to $b$ needs six more steps. Going through $s,x$ permits only the three-step continuation $bsxr$. Leaving by an unknown edge cannot lead back into $s,x$ or the long chain without first returning to $b$ or reaching $r$. Thus the six steps would close a $C_9$ with $bsxr$. This exhausts the two identifications of the boundary vertices.

In the language of Appendix~A, the distinct-endpoint case fails the comparison at $r$ for the pair $p_2,p_3$, whereas the coincident-endpoint case fails the nonedge test. If the check over all earlier junctions in \proc{Extend} is omitted and the single-jump restrictions are retained, the distinct-endpoint case passes all three tests.

\clearpage
\section{The upper construction}\label{sec:upper}

For completeness we verify the construction of F\"uredi and Kim~\cite{FK}. For $n\ge2k-5$ write
\[
 n=k-1+\rho+tD,\qquad 0\le\rho<D,\qquad t\ge1 .
\]
Take disjoint sets $A=\{a,a'\}$, $B=\{b,b'\}$ and $W$ with $|W|=k-5$. Make $A$ and $W$ cliques, leave $B$ independent, and join each vertex of $B$ to every vertex of $A\cup W$. There are no edges between $A$ and $W$. Attach a leaf $f_v$ to each of $\rho$ distinct vertices $v$ of $W$. Call this the base graph. Finally add $t$ pure $a,a'$ paths of length $q$ with disjoint fresh interiors.

The base graph has only $k-1$ nonleaves. A $C_k$ meeting a new interior must traverse the entire new path and return in three steps. A second new path is too long, and a three-step return in the base graph would require $bb'$. The available base lengths between $a,a'$ are exactly $1,2,4,\ldots,k-2$. For length $d\ge4$ use $a,b$, then $d-3$ distinct vertices of $W$, then $b',a'$.

\lead{Two vertices on one new path}
Allow the endpoints. For a nonedge at separation $j$, necessarily $2\le j\le q-1$. Replacing this segment by the added edge gives a path of length $q-j+1$ which closes a $C_k$ with a base path of length $j+2$.

\lead{Internal vertices on different new paths}
Let their distances along the paths from $a$ be $i\le j$. Follow the first path from $a$, cross the new edge and continue along the second path to $a'$. The required base length is $j-i+2$, between two and $q$. Only $j-i=1$ gives the missing length three. In that case reverse the roles of the paths, so the required length is $2-(j-i)=1$.

\lead{A new internal vertex and a base vertex outside $A$}
Go $i$ steps to the nearer end, say $a$. The remaining length $d=k-1-i$ satisfies $5\le k-1-\lfloor q/2\rfloor\le d\le k-2$. Write $W_j$ for a sequence of $j$ distinct vertices of $W$ avoiding any separately named vertex. Up to symmetry the continuations are as follows.
\begin{center}
\begin{tabular}{@{}clc@{}}
\toprule
Target & Sequence starting at $a$ & Free vertices required\\
\midrule
$b$ & $a,a',b',W_{d-3},b$ & $2\le d-3\le k-5$\\
$w$ & $a,a',b,W_{d-4},b',w$ & $1\le d-4\le k-6$\\
$f_w$ & $a,a',b,W_{d-4},w,f_w$ & $1\le d-4\le k-6$\\
\bottomrule
\end{tabular}
\end{center}

\lead{Nonedges of the base graph}
For $aw$ follow a new path to $a'$ and then use $b,w$. For $bb'$ use $ba$, a new path and $a'b'$. Both have length $q+2=k-1$. From $f_v$ start with $f_v,v$ and traverse the remaining vertices of $W$, reserving $w\ne v$ if the target is $w$ or $f_w$. For targets $a,b,w,f_w$, respectively, append
\[
 b,a',b',a\qquad b',a,a',b\qquad b,a,a',b',w\qquad b,a,b',w,f_w .
\]
The first two prefixes have length $k-5$ with four steps to add. The last two have length $k-6$ with five steps to add. This covers every base nonedge.

The graph is therefore $C_k$-saturated and has $e=\binom q2+4+\rho+tq$ edges. In particular
\[
 \Phi=D\binom D2-3-\rho<K,
\]
as required in Section~\ref{sec:intro}.
\clearpage
\appendix
\renewcommand{\thesubsection}{\Alph{section}.\arabic{subsection}}
\section{Verification pseudocode}\label{app:alg}
\subsection{Input and type generation}

Run \proc{Verify} once for each $k=8,\ldots,14$. A failed requirement stops the verification. All loops range over finite sets or lists. Indentation delimits blocks. Lists and graphs passed to recursive calls are copied. A multiset is stored as a sorted list, with equal occurrences retained. Row indices start at zero. On reading $(i,b)$ and the triples of row $a$, form $E_a$ by dropping the third field of each triple and sorting the resulting pairs. Compare types with multiplicities. Nondecreasing tuples are taken in lexicographic order on $(\ell,j)$. A blank list is denoted by $[\,]$.

For one table let $P(i,\ell,j)$ denote the default price, $S_a=(i_a,b_a,E_a)$ the type of special row $a$, $W_a(\ell,j)$ its displayed price and $X(a,\ell,c)$ the deduction from $a$ on meeting row $c$. Use zero for absent $P$ and $X$. For a valid label define the full price by $\gamma_\ell=500(q-|\ell|-\ind_{\ell<0})$. For a root arm use this price, ignoring its zero placeholder. Put $h=\lfloor(k-1)/2\rfloor$, $q=k-3$ and $s(E)=\max_{(\ell,j)\in E}(|\ell|+j)$.

\codehead{Types$(k)$}
\begin{steps}
\step{0}{$\mathcal T\gets\varnothing$}
\step{0}{\For $i=1,\ldots,h$}
\step{1}{$B_i\gets\varnothing$}
\step{1}{\For $\ell\in\{-2,1,\ldots,q\}$ and $j=0,\ldots,h$}
\step{2}{$t\gets|\ell|$}
\step{2}{\If $|i-j|>t$ or $i+j+t>2h+1$ then \skipit}
\step{2}{\If $\ell=-2$ and $\min(i,j)+2>h$ then \skipit}
\step{2}{\If $k$ odd and $i+j+t=k$ and $(j=0\text{ or }i=j=1)$ then \skipit}
\step{2}{Insert $(\ell,j)$ in $B_i$}
\step{1}{\For $d=2,3,4$ and each nondecreasing $d$-tuple $E$ from $B_i$}
\step{2}{\If $d=2$ and $i=h$ then \skipit}
\step{2}{\If $\min_{(\ell,j)\in E}(|\ell|+j)\ne i$ then \skipit}
\step{2}{Insert $(i,0,E)$ in $\mathcal T$}
\step{2}{\If $d>2$, $i<h$ and all labels in $E$ are $1$, insert $(i,1,E)$ in $\mathcal T$}
\step{0}{\RET $(\mathcal T,(B_i)_{i=1}^h)$}
\end{steps}

\codehead{Validate$(P,S,W,X)$ \normalfont after generating the types}
\begin{steps}
\step{0}{\Req all data integral, with distinct default keys, distinct special types and distinct deduction keys}
\step{0}{\For each nonzero $P(i,\ell,j)$ require $1\le i,j\le h$ and $(\ell,j)\in B_i$}
\step{0}{\For $i=1,\ldots,h$ and $(\ell,j)\in B_i$ with $j>0$}
\step{1}{\Req $P(i,\ell,j)\ge0$ and $P(i,\ell,j)+P(j,\ell,i)\le\gamma_\ell$}
\step{0}{\For each special row $a$}
\step{1}{\Req $S_a\in\mathcal T$ and equal arm records have identical prices}
\step{1}{\For each displayed triple $(\ell,j,w)$ in $a$}
\step{2}{\If $j=0$ require $w=0$}
\step{2}{\Else require $0\le w\le\gamma_\ell-P(j,\ell,i_a)$}
\step{0}{\For each listed $(a,\ell,c,x)$}
\step{1}{\Req $a,c$ valid, $(\ell,i_c)\in E_a$, $(\ell,i_a)\in E_c$ and $0<x\le W_a(\ell,i_c)$}
\end{steps}

\clearpage
\subsection{The two inequalities}

For $A=(i,b,E)$ let $p_A(\ell,j)$ be $\gamma_\ell$ when $j=0$, otherwise $W_a(\ell,j)$ if $A=S_a$, and $P(i,\ell,j)$ if $A$ is ordinary. Index the occurrences in $E$ by $u$. Keep a separate set of obstruction keys for each $k$. An empty subset is used only for a single-centre obstruction. When generating $\mathcal L$, sort but do not remove repeated links within a list. For example, two identical arms can both select the same nonzero deduction, hence also the same opposite row. The set $\mathcal L$ removes only duplicate copies of the entire list.

\codehead{Verify$(k)$}
\begin{steps}
\step{0}{Read the table for $k$ in \ref{app:tables}, clear all caches and set $\mathcal O\gets\varnothing$}
\step{0}{$(\mathcal T,B)\gets\proc{Types}(k)$, then run \proc{Validate}$(P,S,W,X)$}
\step{0}{\For each $A=(i,b,E)\in\mathcal T$}
\step{1}{$m\gets500((k-6)\ind_{|E|=2}-q-b)+\sum_{(\ell,j)\in E}p_A(\ell,j)$}
\step{1}{\If $m\le0$}
\step{2}{Insert $(\mathrm{single},A)$ in $\mathcal O$}
\step{2}{\Req \proc{Impossible}$(A,[\,])$, then \skipit}
\step{1}{\If $A$ is ordinary then \skipit}
\step{1}{Let $a$ be the index of $A$. Set $\mathcal L\gets\varnothing$}
\step{1}{\For each occurrence $u$ with record $(\ell,j)$}
\step{2}{$L_u\gets\{\bot\}\cup\{(\ell,c): i_c=j,\ X(a,\ell,c)>0\}$}
\step{1}{\For each vector in $\prod_u L_u$}
\step{2}{Delete all $\bot$ entries, sort the remaining pairs and insert the resulting list in $\mathcal L$}
\step{1}{\For each $L\in\mathcal L$}
\step{2}{$z\gets\sum_{(\ell,c)\in L}X(a,\ell,c)$}
\step{2}{\If $z<m$ or some $(\ell,c)\in L$ has $z-X(a,\ell,c)\ge m$ then \skipit}
\step{2}{Insert $(\mathrm{multiple},a,L)$ in $\mathcal O$}
\step{2}{\Req \proc{Excluded}$(A,[(\ell,S_c):(\ell,c)\in L])$}
\step{0}{\For each special row $a$ and each row $c$ with $0\le c\le a$}
\step{1}{\For each distinct $\ell$ with $(\ell,i_c)\in E_a$ and $(\ell,i_a)\in E_c$}
\step{2}{$z\gets W_a(\ell,i_c)+W_c(\ell,i_a)-X(a,\ell,c)-X(c,\ell,a)$}
\step{2}{\If $z>\gamma_\ell$}
\step{3}{Insert $(\mathrm{pair},c,\ell,a)$ in $\mathcal O$}
\step{3}{\Req \proc{Excluded}$(S_a,[(\ell,S_c)])$}
\step{0}{\RET $|\mathcal T|$ and the three counts in $\mathcal O$, grouped by the first field}
\end{steps}

\codehead{Excluded$(A,L)$ \normalfont for a nonempty list}
\begin{steps}
\step{0}{\For $t=1,\ldots,\min(3,|L|)$}
\step{1}{\For each $t$-subset $I$ of the positions of $L$, in lexicographic order}
\step{2}{\If \proc{Impossible}$(A,L|_I)$ then \RET \Yes}
\step{0}{\RET \No}
\end{steps}
Here $L|_I$ retains the original order. For the call counts in Table~\ref{tab:counts}, sort the links by label and then by opposite row number before replacing the row number by its type. Try subsets in the indicated order. In particular, an unsuccessful search among the subsets of a four-term obstruction causes rejection of the certificate. It never justifies discarding the obstruction.

\clearpage
\subsection{Identifying centres and completing the chains}

A prescribed link $(\ell,A')$ is an incidence at the initial centre whose far endpoint has type $A'$ and selects the same chain. Here and in \proc{Test}, $C$ is the list of centre types and $D_0$ is the list of junction depths, with entry $D_0[v]$ at junction $v$. We use $M$ for the list of chains $(u,v,\ell)$ and $F$ for the list of free arm occurrences $(u,\ell,j)$. Centres are numbered from $0$. The boundary junctions follow them. Append is denoted by $\Vert$. The return values of \proc{Impossible} and \proc{Complete} have opposite meanings.

\codehead{Impossible$(A,L)$ \normalfont (cache by the entire ordered input for this $k$)}
\begin{steps}
\step{0}{\For every partition of the positions of $L$ into blocks, ordered by least position}
\step{1}{\If any block contains two different far-end types then \skipit}
\step{1}{$C\gets[A]$, \quad $M\gets[\,]$}
\step{1}{\For each block $B$ in order}
\step{2}{$v\gets|C|$, append the common type of $B$ to $C$}
\step{2}{\For each $u\in B$ append $(0,v,\ell_u)$ to $M$, where $L_u=(\ell_u,A'_u)$}
\step{1}{$D_0\gets[i_v:v\text{ a centre}]$, with $C_v=(i_v,b_v,E_v)$}
\step{1}{$F\gets[(v,\ell,j):v\text{ in order},\ (\ell,j)\in E_v\text{ in order}]$, including repetitions}
\step{1}{\For each $(u,v,\ell)\in M$}
\step{2}{Remove one $(u,\ell,D_0[v])$ and one $(v,\ell,D_0[u])$ from $F$}
\step{2}{If a removal fails, abandon this partition and go to the next partition}
\step{1}{\If \proc{Complete}$(C,D_0,M,F)$ then \RET \No}
\step{0}{\RET \Yes}
\end{steps}
There is one partition of an empty list. To generate the partitions, start with no blocks and place successive positions in each existing block in turn or in a new last block. Try existing blocks in order of creation before the new block. This also covers several links to one neighbour.

\codehead{Complete$(C,D_0,M,F)$ \normalfont (true if some completion survives)}
\begin{steps}
\step{0}{\If $F$ is empty then \RET \proc{Test}$(C,D_0,M)$}
\step{0}{Remove the first occurrence $(u,\ell,j)$ from $F$}
\step{0}{\For $v=0,\ldots,|D_0|-1$ with $v\ne u$ and $D_0[v]=j$}
\step{1}{$M'\gets M\Vert[(u,v,\ell)]$, \quad $f\gets(v,\ell,D_0[u])$}
\step{1}{\If $f\in F$}
\step{2}{$F'\gets F$ with one occurrence of $f$ removed}
\step{2}{\If \proc{Complete}$(C,D_0,M',F')$ then \RET \Yes}
\step{1}{\If $v\ge |C|$ or $\bigl(|E_v|=4$ and $|\ell|+D_0[u]\ge s(E_v)\bigr)$}
\step{2}{\If \proc{Complete}$(C,D_0,M',F)$ then \RET \Yes}
\step{0}{\RET \proc{Complete}$(C,D_0\Vert[j],M\Vert[(u,|D_0|,\ell)],F)$}
\end{steps}
The second branch for an existing endpoint is tried even if a reverse record was available. For a boundary vertex the disjunction is true without consulting $E_v$. The final branch introduces a fresh boundary vertex, also when $j=0$. Each call removes at least one occurrence. The number of centres is at most five, each initially having at most four arm records. Thus the recursion is finite, even without any symmetry pruning.

\clearpage
\subsection{Expansion and the allowed step lengths}

The following procedures use local data for one completed graph. Create a new vertex of depth $a$ by \proc{New}$(a)$, which also sets its depth $d$. Joining two vertices adds an undirected edge to $Q$. All paths in the scan below are unweighted.

\codehead{Test$(C,D_0,M)$}
\begin{steps}
\step{0}{Create edgeless $Q$ on the junction set $J_0=\{0,\ldots,|D_0|-1\}$ with $d(u)=D_0[u]$}
\step{0}{$B\gets J_0\setminus\{0,\ldots,|C|-1\}$, \quad $O\gets B$, \quad $s(v)\gets d(v)$ for $v\in B$}
\step{0}{\For each $(u,v,\ell)\in M$}
\step{1}{$t\gets|\ell|$. If $u=v$ or $(t=1$ and $uv\in E(Q))$ then \RET \No}
\step{1}{\If $t>1$ and either end is a centre with leaf flag one then \RET \No}
\step{1}{$p\gets u$}
\step{1}{\For $a=1,\ldots,t-1$}
\step{2}{$z\gets\proc{New}(\min(d(u)+a,d(v)+t-a))$. Join $p$ to $z$. Set $p\gets z$}
\step{2}{\If $\ell=-2$ join $z$ to \proc{New}$(d(z)+1)$}
\step{1}{Join $p$ to $v$}
\step{0}{\For each centre $u$ with $C_u=(i,b,E)$}
\step{1}{\If $b=1$ join $u$ to \proc{New}$(i+1)$}
\step{1}{\If $|E|=2$ create two new vertices of depth $i+1$ and make a triangle with $u$}
\step{1}{\If $|E|=4$ add $u$ to $O$ and set $s(u)\gets s(E)$}
\step{0}{\If any depth exceeds $h$ then \RET \No}
\step{0}{Initialise all families $\mathcal F[u,v,t]$ to $\varnothing$ and all step sets $L[u,v]$ to $\varnothing$}
\step{0}{\For each $u\in J_0$, if \proc{Scan}$(u,[u])$ then \RET \No}
\step{0}{\For each edge $uv$ of $Q$ put $1$ in both $L[u,v]$ and $L[v,u]$}
\step{0}{\For each ordered pair of distinct $u,v\in O$}
\step{1}{\For $t=\max(1,s(u)-d(v),s(v)-d(u)),\ldots,k-1$}
\step{2}{\If $\mathcal F[u,v,t]=\varnothing$ insert $t$ in $L[u,v]$}
\step{0}{Clear the local route cache and \RET \proc{Conditions}$(Q,J_0,B,O,d,s,L,\mathcal F)$}
\end{steps}

\codehead{Scan$(u,P)$ \normalfont (true on detecting a forbidden cycle)}
\begin{steps}
\step{0}{$v\gets\mathrm{last}(P)$, \quad $a\gets |P|-1$}
\step{0}{\If $a=k-1$ then \RET the truth value of $uv\in E(Q)$}
\step{0}{\For each neighbour $w$ of $v$ in $Q$ not in $P$}
\step{1}{\If $w\in J_0$ insert $V(P)\setminus\{u\}$ in $\mathcal F[u,w,k-a-1]$}
\step{1}{\If \proc{Scan}$(u,P\Vert[w])$ then \RET \Yes}
\step{0}{\RET \No}
\end{steps}
The families $\mathcal F$ accumulate across calls to \proc{Scan}. Deleting $J_0$ from $Q$ leaves a forest, so every cycle is examined from at least one junction. In a scan ending at $v$, an extension to $w$ has length $a+1$ and its interior is exactly $V(P)\setminus\{u\}$. The empty family allows a jump. A family containing the empty set forbids it. The step sets are symmetric because the scan starts at every junction. A known edge and a jump of another length may connect the same pair. Both lengths are available to \proc{Extend}.

\clearpage
\subsection{Exact lengths and the three tests}

Let $V=V(Q)$ and $V_+=\{v:d(v)>0\}$. In this subsection all arrays pertain to the current $Q$. For an exact-length query $\proc{Can}(x,y,T)$, compute $\delta$ from $y$ on the graph with weight $\min L[u,v]$ for nonempty $L[u,v]$. Initialise $\delta(y)=0$ and all other entries to infinity, then repeat $|V|-1$ times the simultaneous updates
\[
 \delta(u)\gets\min\bigl(\{\delta(u)\}\cup
 \{\delta(v)+\min L[u,v]:L[u,v]\ne\varnothing\}\bigr).
\]
Return $\proc{Extend}([x],[0])$ with this fixed $y,T,\delta$. Cache only completed queries by $(x,y,T)$. The two lists below record vertices and arrival times. Ignoring visited vertices and complementary paths can only decrease the shortest remaining length, so the bound using $\delta$ is safe.

\codehead{Extend$([v_0,\ldots,v_m],[t_0,\ldots,t_m])$}
\begin{steps}
\step{0}{\If $v_m=y$ then \RET the truth value of $t_m=T$}
\step{0}{\For $w\in V\setminus\{v_0,\ldots,v_m\}$ and each $a\in L[v_m,w]$}
\step{1}{$z\gets t_m+a$. If $z+\delta(w)>T$ then \skipit}
\step{1}{\If $w=y$ and $z\ne T$ then \skipit}
\step{1}{$ok\gets$ \Yes}
\step{1}{\If $w\in J_0$}
\step{2}{\For $0\le i\le m$ with $v_i\in J_0$}
\step{3}{\For $I\in\mathcal F[v_i,w,z-t_i]$}
\step{4}{\If $I\cap\{v_{i+1},\ldots,v_m\}=\varnothing$ set $ok\gets$ \No}
\step{1}{\If $ok$ and \proc{Extend}$([v_0,\ldots,v_m,w],[t_0,\ldots,t_m,z])$ then \RET \Yes}
\step{0}{\RET \No}
\end{steps}

\codehead{Conditions$(Q,J_0,B,O,d,s,L,\mathcal F)$}
\begin{steps}
\step{0}{\If $k$ is odd}
\step{1}{\For $u\in V_+$ in order of increasing depth}
\step{2}{\If $d(u)=1$ set $H_u\gets\{u\}$}
\step{2}{\Else}
\step{3}{$H_u\gets\{\ast\}$ if $u\in O$, otherwise $H_u\gets\varnothing$}
\step{3}{\For $v\in V_+$ with $d(v)<d(u)$ and $d(u)-d(v)\in L[u,v]$ set $H_u\gets H_u\cup H_v$}
\step{2}{\If $H_u=\varnothing$ then \RET \No}
\step{1}{\For $uv\in E(Q)$ with $d(u)=d(v)=h$, if $H_u\cap H_v=\varnothing$ then \RET \No}
\step{0}{\For each unordered pair of distinct $x,y\in V$ with $\{x,y\}\not\subseteq B$}
\step{1}{\If $1\notin L[x,y]$ and \proc{Can}$(x,y,k-1)$ is false then \RET \No}
\step{0}{\For each $r\in B$ with $d(r)=0$}
\step{1}{For $u\ne r$ initialise $A(u)\gets s(u)$ if $u\in O$ and $A(u)\gets k$ otherwise}
\step{1}{Repeat $k$ times, simultaneously for all $u\ne r$}
\step{2}{$A(u)\gets\min(\{A(u)\}\cup\{1+A(v):uv\in E(Q),\ v\ne r\})$}
\step{1}{\For $x,y\in V_+$ with $A(x)>h$ and $A(x)+A(y)\ge k$, allowing $x=y$}
\step{2}{\If no $j\in\{1,\ldots,k-2\}$ satisfies both \proc{Can}$(x,r,j)$ and \proc{Can}$(y,r,k-1-j)$ then \RET \No}
\step{0}{\RET \Yes}
\end{steps}

The updates for $A$ compute the truncated minimum in Section~\ref{sec:verify}. Any value below $k$ uses fewer than $k$ known edges. In the final loop at least one of the two bounds must exceed $h$, since $2h<k$. Reversing the order of the pair if necessary therefore loses no test. All route queries use positive steps and distinct displayed vertices, so the search terminates.
\clearpage
\section{Integer certificates}\label{app:tables}

\setcounter{table}{0}
\renewcommand{\thetable}{\Alph{section}.\arabic{table}}
\renewcommand{\theHtable}{cert.\arabic{table}}
\newcommand{\certificate}[1]{%
  \par\addvspace{1.4\baselineskip}%
  \refstepcounter{table}\label{cert:#1}%
  \addcontentsline{lot}{table}{\protect\numberline{\thetable}Certificate for $k=#1$}%
  \addcontentsline{toc}{subsection}{Table~\thetable. Certificate for \texorpdfstring{$k=#1$}{k = #1}}%
  \noindent{\large\bfseries Table~\thetable.\enspace Certificate for $k=#1$}\par\nobreak\medskip}
\newcommand{\continuedcertificate}[1]{%
  \noindent{\bfseries Table~\ref{cert:#1}\quad $k=#1$\quad (continued)}\par\nobreak}
Tables~\ref{cert:8}--\ref{cert:14} give the complete inputs for $k=8,\ldots,14$, respectively. All amounts are integers in units of $1/500$. Identify each block by its heading. The order of the blocks is immaterial, so the deductions may precede some or all of the special rows. Within each block, read down each panel, taking the panels from left to right.
\begin{itemize}
\item The default block lists $P(i,\ell,j)$ by row $(i,\ell)$ and column $j$. An omitted row has all entries zero. Zeros in inadmissible positions are padding. The root column $j=0$ is never looked up.
\item In the special block, row $a$ gives $i,b$ and all triples $(\ell,j,w)$, one per selected arm. Row numbers start at zero in each table and continue across page breaks. A root entry has placeholder $w=0$ and pays full capacity. For $j>0$, even a zero overrides the default.
\item A deduction $(a,\ell,c,x)$ specifies $X(a,\ell,c)=x$ at row $a$ only. Missing entries are zero. If $a=c$ the same rule applies at each end.
\end{itemize}
The three check sums are the sum of the default entries, the sum of the displayed special prices $w$ with multiplicity, and the sum of the deductions $x$, respectively. For example, the two entries $(1,2,504)$ in a single row describe two distinct arms. The label $-2$ always denotes a two-edge chain with a leaf at its midpoint.
\certificate{8}
\noindent{\small Check sums $(\Sigma_P,\Sigma_S,\Sigma_X)=(17287,34112,14)$.}\par
\par\smallskip\noindent{\small\bfseries Default prices}\par\nobreak\smallskip
\begingroup\fontsize{9.5}{12}\selectfont\setlength{\tabcolsep}{1.4pt}\thinmuskip=1mu\relax
\noindent
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrr@{\hspace{2em}}rrrrr@{}}\toprule
$i$ & $\ell$ & $j=1$ & $j=2$ & $j=3$ & $i$ & $\ell$ & $j=1$ & $j=2$ & $j=3$\\[-1pt]\cmidrule(lr){1-5}\cmidrule(lr){6-10}
1 & $-2$ & 346 & 158 & 0 & 2 & $2$ & 1168 & 749 & 742 \\
1 & $1$ & 512 & 492 & 0 & 2 & $3$ & 673 & 336 & 0 \\
1 & $2$ & 504 & 331 & 346 & 2 & $4$ & 499 & 0 & 0 \\
1 & $3$ & 346 & 326 & 247 & 3 & $-2$ & 999 & 0 & 0 \\
1 & $4$ & 244 & 0 & 0 & 3 & $1$ & 0 & 1009 & 757 \\
2 & $-2$ & 747 & 0 & 0 & 3 & $2$ & 1009 & 757 & 0 \\
2 & $1$ & 1494 & 992 & 757 & 3 & $3$ & 747 & 0 & 0 \\
\bottomrule\end{tabular*}\par\endgroup
\par\smallskip\noindent{\small\bfseries Special rows 0--26}\par\nobreak\smallskip
\begingroup\fontsize{9}{11.5}\selectfont\setlength{\tabcolsep}{1.4pt}\thinmuskip=1mu\relax
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrl@{\hspace{2em}}rrrl@{}}\toprule
$a$ & $i$ & $b$ & $(\ell,j,w)$ for each occurrence & $a$ & $i$ & $b$ & $(\ell,j,w)$ for each occurrence\\[-1pt]\cmidrule(lr){1-4}\cmidrule(lr){5-8}
0 & 1 & 0 & $(1,0,0)\,(1,2,504)\,(4,2,0)$ & 14 & 2 & 0 & $(1,1,1507)\,(3,2,497)\,(4,1,499)$ \\
1 & 1 & 0 & $(1,0,0)\,(1,2,504)\,(5,1,0)$ & 15 & 2 & 0 & $(1,1,1504)\,(4,0,0)\,(4,0,0)$ \\
2 & 1 & 0 & $(-2,2,173)\,(1,0,0)\,(2,2,331)$ & 16 & 2 & 0 & $(1,1,1504)\,(4,0,0)\,(4,1,499)$ \\
3 & 1 & 0 & $(-2,2,252)\,(-2,2,252)\,(1,0,0)$ & 17 & 2 & 0 & $(1,1,1504)\,(4,1,499)\,(4,1,499)$ \\
4 & 1 & 0 & $(-2,2,178)\,(1,0,0)\,(3,2,326)$ & 18 & 2 & 0 & $(-2,0,0)\,(1,2,1007)\,(3,2,497)$ \\
5 & 1 & 0 & $(-2,2,252)\,(1,0,0)\,(3,3,252)$ & 19 & 2 & 0 & $(-2,0,0)\,(1,2,1004)\,(4,1,499)$ \\
6 & 1 & 0 & $(-2,2,252)\,(1,0,0)\,(4,1,252)$ & 20 & 2 & 0 & $(-2,0,0)\,(-2,1,754)\,(2,2,749)$ \\
7 & 1 & 0 & $(1,0,0)\,(4,1,254)\,(4,1,254)$ & 21 & 2 & 0 & $(-2,0,0)\,(-2,1,762)\,(2,3,742)$ \\
8 & 1 & 0 & $(1,0,0)\,(1,2,504)\,(4,2,0)\,(4,2,0)$ & 22 & 2 & 0 & $(-2,0,0)\,(-2,1,752)\,(-2,1,752)$ \\
9 & 1 & 0 & $(1,0,0)\,(1,2,504)\,(4,2,0)\,(5,1,0)$ & 23 & 2 & 0 & $(-2,0,0)\,(-2,1,841)\,(3,1,663)$ \\
10 & 1 & 0 & $(-2,2,168)\,(-2,2,168)\,(-2,2,168)\,(1,0,0)$ & 24 & 2 & 0 & $(-2,0,0)\,(-2,1,841)\,(3,2,663)$ \\
11 & 1 & 1 & $(1,0,0)\,(1,2,504)\,(1,2,504)$ & 25 & 2 & 0 & $(-2,0,0)\,(-2,1,509)\,(3,2,497)\,(3,2,497)$ \\
12 & 2 & 0 & $(1,1,1504)\,(3,2,502)\,(3,2,502)$ & 26 & 3 & 0 & $(-2,1,999)\,(3,1,752)\,(3,1,752)$ \\
13 & 2 & 0 & $(1,1,1507)\,(3,2,497)\,(4,0,0)$ &  &  &  &  \\
\bottomrule\end{tabular*}\par\endgroup
\par\smallskip\noindent{\small\bfseries Directed deductions}\par\nobreak\smallskip
\begingroup\fontsize{9.5}{12}\selectfont\setlength{\tabcolsep}{1.4pt}\thinmuskip=1mu\relax
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrr@{\hspace{2em}}rrrr@{\hspace{2em}}rrrr@{\hspace{2em}}rrrr@{}}\toprule
$a$ & $\ell$ & $c$ & $x$ & $a$ & $\ell$ & $c$ & $x$ & $a$ & $\ell$ & $c$ & $x$ & $a$ & $\ell$ & $c$ & $x$\\[-1pt]\cmidrule(lr){1-4}\cmidrule(lr){5-8}\cmidrule(lr){9-12}\cmidrule(lr){13-16}
7 & $4$ & 7 & 4 & 11 & $1$ & 12 & 3 & 12 & $1$ & 11 & 5 & 12 & $3$ & 12 & 2 \\
\bottomrule\end{tabular*}\par\endgroup
\clearpage
\certificate{9}
\noindent{\small Check sums $(\Sigma_P,\Sigma_S,\Sigma_X)=(45321,540053,6923)$.}\par
\par\smallskip\noindent{\small\bfseries Default prices}\par\nobreak\smallskip
\begingroup\fontsize{8.5}{10.1}\selectfont\setlength{\tabcolsep}{1.4pt}\thinmuskip=1mu\relax
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrrr@{\hspace{2em}}rrrrrr@{}}\toprule
$i$ & $\ell$ & $j=1$ & $j=2$ & $j=3$ & $j=4$ & $i$ & $\ell$ & $j=1$ & $j=2$ & $j=3$ & $j=4$\\[-1pt]\cmidrule(lr){1-6}\cmidrule(lr){7-12}
1 & $-2$ & 502 & 467 & 2 & 0 & 3 & $-2$ & 1244 & 762 & 0 & 0 \\
1 & $1$ & 967 & 37 & 0 & 0 & 3 & $1$ & 0 & 1592 & 1249 & 1263 \\
1 & $2$ & 502 & 502 & 314 & 0 & 3 & $2$ & 1685 & 1047 & 999 & 956 \\
1 & $3$ & 502 & 502 & 467 & 440 & 3 & $3$ & 1032 & 823 & 712 & 0 \\
1 & $4$ & 499 & 237 & 190 & 49 & 3 & $4$ & 749 & 496 & 0 & 0 \\
1 & $5$ & 247 & 26 & 0 & 0 & 3 & $5$ & 497 & 0 & 0 & 0 \\
2 & $-2$ & 1032 & 722 & 727 & 299 & 4 & $-2$ & 0 & 1027 & 0 & 0 \\
2 & $1$ & 1997 & 1204 & 494 & 0 & 4 & $1$ & 0 & 0 & 1199 & 1074 \\
2 & $2$ & 1204 & 999 & 952 & 799 & 4 & $2$ & 0 & 1199 & 1043 & 0 \\
2 & $3$ & 997 & 737 & 676 & 527 & 4 & $3$ & 1059 & 902 & 0 & 0 \\
2 & $4$ & 747 & 422 & 246 & 0 & 4 & $4$ & 949 & 0 & 0 & 0 \\
2 & $5$ & 473 & 57 & 0 & 0 &  &  &  &  &  &  \\
\bottomrule\end{tabular*}\par\endgroup
\par\smallskip\noindent{\small\bfseries Special rows 0--29}\par\nobreak\smallskip
\begingroup\fontsize{8.3}{9.8}\selectfont\setlength{\tabcolsep}{1.4pt}\thinmuskip=1mu\relax
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrl@{\hspace{2em}}rrrl@{}}\toprule
$a$ & $i$ & $b$ & $(\ell,j,w)$ for each occurrence & $a$ & $i$ & $b$ & $(\ell,j,w)$ for each occurrence\\[-1pt]\cmidrule(lr){1-4}\cmidrule(lr){5-8}
0 & 1 & 0 & $(1,0,0)\,(1,2,252)\,(1,2,252)$ & 15 & 1 & 0 & $(-2,3,254)\,(1,0,0)\,(4,1,249)$ \\
1 & 1 & 0 & $(1,0,0)\,(1,2,349)\,(2,3,155)$ & 16 & 1 & 0 & $(-2,3,252)\,(1,0,0)\,(4,2,252)$ \\
2 & 1 & 0 & $(-2,3,55)\,(1,0,0)\,(1,2,502)$ & 17 & 1 & 0 & $(-2,3,254)\,(1,0,0)\,(4,3,249)$ \\
3 & 1 & 0 & $(1,0,0)\,(1,2,407)\,(3,4,97)$ & 18 & 1 & 0 & $(-2,3,4)\,(1,0,0)\,(5,0,0)$ \\
4 & 1 & 0 & $(1,0,0)\,(1,2,252)\,(4,2,252)$ & 19 & 1 & 0 & $(-2,3,254)\,(1,0,0)\,(5,1,249)$ \\
5 & 1 & 0 & $(1,0,0)\,(1,2,407)\,(4,3,97)$ & 20 & 1 & 0 & $(1,0,0)\,(4,2,252)\,(4,2,252)$ \\
6 & 1 & 0 & $(1,0,0)\,(1,2,454)\,(4,4,49)$ & 21 & 1 & 0 & $(1,0,0)\,(4,2,252)\,(5,1,252)$ \\
7 & 1 & 0 & $(1,0,0)\,(1,2,254)\,(5,1,249)$ & 22 & 1 & 0 & $(1,0,0)\,(5,1,252)\,(5,1,252)$ \\
8 & 1 & 0 & $(1,0,0)\,(1,2,502)\,(5,2,2)$ & 23 & 1 & 0 & $(1,0,0)\,(1,2,168)\,(1,2,168)\,(1,2,168)$ \\
9 & 1 & 0 & $(1,0,0)\,(1,2,502)\,(5,3,2)$ & 24 & 1 & 0 & $(1,0,0)\,(1,2,252)\,(1,2,252)\,(2,3,0)$ \\
10 & 1 & 0 & $(-2,3,254)\,(1,0,0)\,(2,3,249)$ & 25 & 1 & 0 & $(-2,3,0)\,(1,0,0)\,(1,2,252)\,(1,2,252)$ \\
11 & 1 & 0 & $(-2,2,249)\,(-2,3,254)\,(1,0,0)$ & 26 & 1 & 0 & $(1,0,0)\,(1,2,252)\,(1,2,252)\,(4,2,0)$ \\
12 & 1 & 0 & $(-2,3,252)\,(-2,3,252)\,(1,0,0)$ & 27 & 1 & 0 & $(1,0,0)\,(1,2,252)\,(1,2,252)\,(4,3,0)$ \\
13 & 1 & 0 & $(-2,3,254)\,(1,0,0)\,(3,3,249)$ & 28 & 1 & 0 & $(1,0,0)\,(1,2,252)\,(1,2,252)\,(4,4,0)$ \\
14 & 1 & 0 & $(-2,3,254)\,(1,0,0)\,(3,4,249)$ & 29 & 1 & 0 & $(1,0,0)\,(1,2,252)\,(1,2,252)\,(5,1,0)$ \\
\bottomrule\end{tabular*}\par\endgroup
\par\smallskip\noindent{\small\bfseries Directed deductions}\par\nobreak\smallskip
\begingroup\fontsize{8.5}{10.1}\selectfont\setlength{\tabcolsep}{1.4pt}\thinmuskip=1mu\relax
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrr@{\hspace{2em}}rrrr@{\hspace{2em}}rrrr@{\hspace{2em}}rrrr@{\hspace{2em}}rrrr@{}}\toprule
$a$ & $\ell$ & $c$ & $x$ & $a$ & $\ell$ & $c$ & $x$ & $a$ & $\ell$ & $c$ & $x$ & $a$ & $\ell$ & $c$ & $x$ & $a$ & $\ell$ & $c$ & $x$\\[-1pt]\cmidrule(lr){1-4}\cmidrule(lr){5-8}\cmidrule(lr){9-12}\cmidrule(lr){13-16}\cmidrule(lr){17-20}
2 & $-2$ & 228 & 14 & 88 & $5$ & 123 & 154 & 109 & $4$ & 110 & 78 & 123 & $5$ & 174 & 19 & 197 & $5$ & 186 & 6 \\
2 & $-2$ & 230 & 37 & 89 & $1$ & 77 & 48 & 110 & $1$ & 77 & 249 & 139 & $-2$ & 139 & 4 & 197 & $5$ & 197 & 48 \\
2 & $1$ & 201 & 52 & 89 & $4$ & 232 & 14 & 110 & $1$ & 78 & 81 & 149 & $1$ & 77 & 46 & 201 & $1$ & 2 & 42 \\
82 & $1$ & 37 & 119 & 89 & $4$ & 247 & 33 & 110 & $4$ & 109 & 2 & 149 & $1$ & 211 & 47 & 201 & $1$ & 37 & 61 \\
82 & $1$ & 77 & 152 & 90 & $-2$ & 228 & 9 & 110 & $4$ & 110 & 77 & 149 & $4$ & 247 & 18 & 201 & $1$ & 77 & 94 \\
82 & $1$ & 211 & 152 & 90 & $-2$ & 230 & 9 & 110 & $4$ & 113 & 81 & 149 & $5$ & 123 & 47 & 201 & $1$ & 204 & 43 \\
82 & $4$ & 247 & 18 & 90 & $-2$ & 232 & 9 & 110 & $4$ & 182 & 30 & 153 & $1$ & 77 & 81 & 201 & $1$ & 207 & 46 \\
\bottomrule\end{tabular*}\par\endgroup
\clearpage
\continuedcertificate{9}
\par\smallskip\noindent{\small\bfseries Special rows 30--144}\par\nobreak\smallskip
\begingroup\fontsize{8.3}{10.1}\selectfont\setlength{\tabcolsep}{1.4pt}\thinmuskip=1mu\relax
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrl@{\hspace{2em}}rrrl@{}}\toprule
$a$ & $i$ & $b$ & $(\ell,j,w)$ for each occurrence & $a$ & $i$ & $b$ & $(\ell,j,w)$ for each occurrence\\[-1pt]\cmidrule(lr){1-4}\cmidrule(lr){5-8}
30 & 1 & 0 & $(1,0,0)\,(1,2,252)\,(1,2,252)\,(5,2,0)$ & 88 & 2 & 0 & $(-2,2,757)\,(1,1,2172)\,(5,2,257)$ \\
31 & 1 & 0 & $(1,0,0)\,(1,2,252)\,(1,2,252)\,(5,3,0)$ & 89 & 2 & 0 & $(-2,3,727)\,(1,1,2046)\,(4,3,280)$ \\
32 & 1 & 0 & $(1,0,0)\,(1,2,252)\,(1,2,252)\,(6,2,0)$ & 90 & 2 & 0 & $(-2,3,737)\,(1,1,2164)\,(5,2,123)$ \\
33 & 1 & 0 & $(-2,3,17)\,(1,0,0)\,(1,2,172)\,(2,3,314)$ & 91 & 2 & 0 & $(-2,4,299)\,(-2,4,299)\,(1,1,2404)$ \\
34 & 1 & 0 & $(1,0,0)\,(1,2,454)\,(2,3,0)\,(4,4,49)$ & 92 & 2 & 0 & $(-2,4,299)\,(1,1,2462)\,(3,3,242)$ \\
35 & 1 & 0 & $(1,0,0)\,(1,2,502)\,(2,3,2)\,(5,2,0)$ & 93 & 2 & 0 & $(-2,4,299)\,(1,1,2177)\,(3,4,527)$ \\
36 & 1 & 0 & $(1,0,0)\,(1,2,187)\,(2,3,314)\,(5,3,2)$ & 94 & 2 & 0 & $(-2,4,299)\,(1,1,2282)\,(4,2,422)$ \\
\bottomrule\end{tabular*}\par\endgroup
\clearpage
\continuedcertificate{9}
\par\smallskip\noindent{\small\bfseries Special rows 145--258}\par\nobreak\smallskip
\begingroup\fontsize{8.3}{10.1}\selectfont\setlength{\tabcolsep}{1.4pt}\thinmuskip=1mu\relax
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrl@{\hspace{2em}}rrrl@{}}\toprule
$a$ & $i$ & $b$ & $(\ell,j,w)$ for each occurrence & $a$ & $i$ & $b$ & $(\ell,j,w)$ for each occurrence\\[-1pt]\cmidrule(lr){1-4}\cmidrule(lr){5-8}
145 & 2 & 0 & $(-2,4,299)\,(1,1,2462)\,(1,3,242)\,(6,1,0)$ & 202 & 2 & 1 & $(1,1,1946)\,(1,3,519)\,(1,3,519)\,(1,3,519)$ \\
146 & 2 & 0 & $(1,1,1997)\,(1,3,584)\,(4,2,422)\,(5,2,0)$ & 203 & 3 & 0 & $(-2,2,762)\,(1,2,1695)\,(4,2,547)$ \\
147 & 2 & 0 & $(1,1,1777)\,(1,3,804)\,(4,2,422)\,(6,1,0)$ & 204 & 3 & 0 & $(-2,2,762)\,(1,2,1742)\,(5,1,499)$ \\
148 & 2 & 0 & $(1,1,1922)\,(1,3,589)\,(4,3,246)\,(4,3,246)$ & 205 & 3 & 0 & $(1,2,1698)\,(3,2,809)\,(4,2,496)$ \\
149 & 2 & 0 & $(1,1,2044)\,(1,3,637)\,(4,3,265)\,(5,2,105)$ & 206 & 3 & 0 & $(1,2,1681)\,(3,2,823)\,(5,1,499)$ \\
150 & 2 & 0 & $(1,1,1864)\,(1,3,804)\,(4,3,335)\,(6,1,0)$ & 207 & 3 & 0 & $(1,2,1745)\,(3,3,712)\,(4,2,547)$ \\
151 & 2 & 0 & $(1,1,2462)\,(1,3,42)\,(5,0,0)\,(6,1,0)$ & 208 & 3 & 0 & $(1,2,1827)\,(3,3,712)\,(5,1,464)$ \\
\bottomrule\end{tabular*}\par\endgroup
\clearpage
\certificate{10}
\noindent{\small Check sums $(\Sigma_P,\Sigma_S,\Sigma_X)=(51054,37569,10)$.}\par
\par\smallskip\noindent{\small\bfseries Default prices}\par\nobreak\smallskip
\begingroup\fontsize{10}{15}\selectfont\setlength{\tabcolsep}{1.4pt}\thinmuskip=1mu\relax
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrrr@{\hspace{2em}}rrrrrr@{}}\toprule
$i$ & $\ell$ & $j=1$ & $j=2$ & $j=3$ & $j=4$ & $i$ & $\ell$ & $j=1$ & $j=2$ & $j=3$ & $j=4$\\[-1pt]\cmidrule(lr){1-6}\cmidrule(lr){7-12}
1 & $-2$ & 257 & 492 & 469 & 0 & 2 & $6$ & 499 & 0 & 0 & 0 \\
1 & $1$ & 512 & 492 & 0 & 0 & 3 & $-2$ & 1529 & 1009 & 0 & 0 \\
1 & $2$ & 504 & 492 & 492 & 0 & 3 & $1$ & 0 & 1984 & 1009 & 1009 \\
1 & $3$ & 257 & 257 & 257 & 257 & 3 & $2$ & 1574 & 1009 & 1009 & 1009 \\
1 & $4$ & 257 & 257 & 257 & 247 & 3 & $3$ & 1009 & 1009 & 999 & 0 \\
1 & $5$ & 257 & 257 & 12 & 0 & 3 & $4$ & 1009 & 987 & 0 & 0 \\
1 & $6$ & 247 & 0 & 0 & 0 & 3 & $5$ & 964 & 0 & 0 & 0 \\
2 & $-2$ & 1007 & 997 & 762 & 512 & 4 & $-2$ & 0 & 1168 & 0 & 0 \\
2 & $1$ & 2494 & 1004 & 1007 & 0 & 4 & $1$ & 0 & 0 & 1168 & 1168 \\
2 & $2$ & 1007 & 1007 & 762 & 742 & 4 & $2$ & 0 & 1168 & 1168 & 0 \\
2 & $3$ & 762 & 762 & 742 & 742 & 4 & $3$ & 1168 & 1168 & 0 & 0 \\
2 & $4$ & 762 & 742 & 512 & 0 & 4 & $4$ & 1168 & 0 & 0 & 0 \\
2 & $5$ & 742 & 497 & 0 & 0 &  &  &  &  &  &  \\
\bottomrule\end{tabular*}\par\endgroup
\par\smallskip\noindent{\small\bfseries Special rows 0--17}\par\nobreak\smallskip
\begingroup\fontsize{9.5}{14}\selectfont\setlength{\tabcolsep}{1.4pt}\thinmuskip=1mu\relax
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrl@{\hspace{2em}}rrrl@{}}\toprule
$a$ & $i$ & $b$ & $(\ell,j,w)$ for each occurrence & $a$ & $i$ & $b$ & $(\ell,j,w)$ for each occurrence\\[-1pt]\cmidrule(lr){1-4}\cmidrule(lr){5-8}
0 & 1 & 0 & $(1,0,0)\,(1,2,504)\,(6,2,0)$ & 9 & 2 & 0 & $(1,1,2507)\,(5,2,497)\,(6,1,499)$ \\
1 & 1 & 0 & $(1,0,0)\,(1,2,504)\,(7,1,0)$ & 10 & 2 & 0 & $(1,1,2504)\,(6,0,0)\,(6,0,0)$ \\
2 & 1 & 0 & $(-2,3,469)\,(1,0,0)\,(5,3,34)$ & 11 & 2 & 0 & $(1,1,2504)\,(6,0,0)\,(6,1,499)$ \\
3 & 1 & 0 & $(1,0,0)\,(6,1,252)\,(6,1,252)$ & 12 & 2 & 0 & $(1,1,2504)\,(6,1,499)\,(6,1,499)$ \\
4 & 1 & 0 & $(1,0,0)\,(1,2,504)\,(6,2,0)\,(6,2,0)$ & 13 & 2 & 0 & $(-2,0,0)\,(-2,2,1002)\,(5,2,502)$ \\
5 & 1 & 0 & $(-2,3,434)\,(1,0,0)\,(5,3,34)\,(5,3,34)$ & 14 & 3 & 0 & $(-2,1,1529)\,(3,3,999)\,(5,1,974)$ \\
6 & 1 & 1 & $(1,0,0)\,(1,2,504)\,(1,2,504)$ & 15 & 3 & 0 & $(-2,1,1529)\,(4,2,987)\,(5,1,987)$ \\
7 & 2 & 0 & $(1,1,2504)\,(5,2,502)\,(5,2,502)$ & 16 & 3 & 0 & $(-2,1,1517)\,(5,0,0)\,(5,1,987)$ \\
8 & 2 & 0 & $(1,1,2507)\,(5,2,497)\,(6,0,0)$ & 17 & 3 & 0 & $(-2,1,1529)\,(5,1,987)\,(5,1,987)$ \\
\bottomrule\end{tabular*}\par\endgroup
\par\smallskip\noindent{\small\bfseries Directed deductions}\par\nobreak\smallskip
\begingroup\fontsize{10}{15}\selectfont\setlength{\tabcolsep}{1.4pt}\thinmuskip=1mu\relax
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrr@{\hspace{2em}}rrrr@{\hspace{2em}}rrrr@{}}\toprule
$a$ & $\ell$ & $c$ & $x$ & $a$ & $\ell$ & $c$ & $x$ & $a$ & $\ell$ & $c$ & $x$\\[-1pt]\cmidrule(lr){1-4}\cmidrule(lr){5-8}\cmidrule(lr){9-12}
6 & $1$ & 7 & 3 & 7 & $1$ & 6 & 5 & 7 & $5$ & 7 & 2 \\
\bottomrule\end{tabular*}\par\endgroup
\clearpage
\certificate{11}
\noindent{\small Check sums $(\Sigma_P,\Sigma_S,\Sigma_X)=(113319,599642,3675)$.}\par
\par\smallskip\noindent{\small\bfseries Default prices}\par\nobreak\smallskip
\begingroup\fontsize{9.5}{13.5}\selectfont\setlength{\tabcolsep}{1.4pt}\thinmuskip=1mu\relax
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrrrr@{\hspace{2em}}rrrrrrr@{}}\toprule
$i$ & $\ell$ & $j=1$ & $j=2$ & $j=3$ & $j=4$ & $j=5$ & $i$ & $\ell$ & $j=1$ & $j=2$ & $j=3$ & $j=4$ & $j=5$\\[-1pt]\cmidrule(lr){1-7}\cmidrule(lr){8-14}
1 & $-2$ & 503 & 503 & 1 & 0 & 0 & 3 & $3$ & 1263 & 1263 & 1249 & 1116 & 1240 \\
1 & $1$ & 669 & 334 & 0 & 0 & 0 & 3 & $4$ & 1263 & 1013 & 999 & 898 & 0 \\
1 & $2$ & 503 & 503 & 361 & 0 & 0 & 3 & $5$ & 1013 & 884 & 746 & 0 & 0 \\
1 & $3$ & 503 & 503 & 503 & 442 & 0 & 3 & $6$ & 749 & 496 & 0 & 0 & 0 \\
1 & $4$ & 503 & 503 & 503 & 503 & 503 & 3 & $7$ & 497 & 0 & 0 & 0 & 0 \\
1 & $5$ & 503 & 489 & 486 & 334 & 169 & 4 & $-2$ & 0 & 1737 & 1383 & 0 & 0 \\
1 & $6$ & 499 & 257 & 143 & 26 & 0 & 4 & $1$ & 0 & 0 & 2236 & 1383 & 1383 \\
1 & $7$ & 247 & 0 & 0 & 0 & 0 & 4 & $2$ & 0 & 2072 & 1383 & 1383 & 1383 \\
2 & $-2$ & 1062 & 1062 & 1062 & 442 & 0 & 4 & $3$ & 2057 & 1383 & 1383 & 1249 & 0 \\
2 & $1$ & 2997 & 1062 & 494 & 0 & 0 & 4 & $4$ & 1383 & 1152 & 1101 & 0 & 0 \\
2 & $2$ & 1062 & 1062 & 1062 & 927 & 0 & 4 & $5$ & 1165 & 884 & 0 & 0 & 0 \\
2 & $3$ & 1062 & 1062 & 1062 & 1062 & 1013 & 4 & $6$ & 973 & 0 & 0 & 0 & 0 \\
2 & $4$ & 1062 & 999 & 986 & 847 & 740 & 5 & $-2$ & 0 & 0 & 1486 & 0 & 0 \\
2 & $5$ & 1009 & 749 & 615 & 526 & 0 & 5 & $1$ & 0 & 0 & 0 & 1486 & 1259 \\
2 & $6$ & 742 & 473 & 246 & 0 & 0 & 5 & $2$ & 0 & 0 & 1486 & 1259 & 0 \\
2 & $7$ & 497 & 79 & 0 & 0 & 0 & 5 & $3$ & 0 & 1486 & 1259 & 0 & 0 \\
3 & $-2$ & 2244 & 1263 & 1249 & 1116 & 1013 & 5 & $4$ & 1486 & 1259 & 0 & 0 & 0 \\
3 & $1$ & 0 & 2610 & 1263 & 1263 & 0 & 5 & $5$ & 1259 & 0 & 0 & 0 & 0 \\
3 & $2$ & 2638 & 1263 & 1263 & 1263 & 1263 &  &  &  &  &  &  &  \\
\bottomrule\end{tabular*}\par\endgroup
\par\smallskip\noindent{\small\bfseries Directed deductions}\par\nobreak\smallskip
\begingroup\fontsize{9.5}{13.5}\selectfont\setlength{\tabcolsep}{1.4pt}\thinmuskip=1mu\relax
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrr@{\hspace{2em}}rrrr@{\hspace{2em}}rrrr@{\hspace{2em}}rrrr@{\hspace{2em}}rrrr@{}}\toprule
$a$ & $\ell$ & $c$ & $x$ & $a$ & $\ell$ & $c$ & $x$ & $a$ & $\ell$ & $c$ & $x$ & $a$ & $\ell$ & $c$ & $x$ & $a$ & $\ell$ & $c$ & $x$\\[-1pt]\cmidrule(lr){1-4}\cmidrule(lr){5-8}\cmidrule(lr){9-12}\cmidrule(lr){13-16}\cmidrule(lr){17-20}
16 & $-2$ & 182 & 68 & 50 & $7$ & 78 & 78 & 71 & $6$ & 70 & 29 & 118 & $1$ & 155 & 3 & 151 & $1$ & 160 & 327 \\
16 & $1$ & 151 & 68 & 50 & $7$ & 84 & 78 & 71 & $6$ & 71 & 26 & 118 & $1$ & 159 & 108 & 159 & $1$ & 50 & 25 \\
47 & $1$ & 0 & 52 & 51 & $-2$ & 206 & 121 & 71 & $6$ & 74 & 18 & 118 & $7$ & 74 & 4 & 159 & $1$ & 151 & 29 \\
47 & $1$ & 43 & 52 & 54 & $-2$ & 202 & 44 & 71 & $6$ & 159 & 76 & 118 & $7$ & 78 & 76 & 159 & $6$ & 71 & 13 \\
47 & $1$ & 159 & 103 & 54 & $1$ & 43 & 44 & 75 & $1$ & 43 & 166 & 118 & $7$ & 84 & 76 & 159 & $6$ & 75 & 29 \\
47 & $6$ & 185 & 51 & 66 & $1$ & 43 & 88 & 75 & $6$ & 155 & 21 & 151 & $1$ & 0 & 140 & 159 & $6$ & 78 & 27 \\
47 & $6$ & 190 & 52 & 66 & $6$ & 159 & 89 & 75 & $6$ & 159 & 82 & 151 & $1$ & 43 & 140 & 160 & $1$ & 151 & 11 \\
50 & $1$ & 43 & 166 & 70 & $1$ & 43 & 6 & 75 & $6$ & 160 & 26 & 151 & $1$ & 154 & 174 & 160 & $6$ & 66 & 4 \\
50 & $1$ & 155 & 86 & 70 & $6$ & 70 & 3 & 114 & $1$ & 43 & 24 & 151 & $1$ & 155 & 86 & 160 & $6$ & 71 & 4 \\
50 & $1$ & 159 & 166 & 71 & $1$ & 43 & 132 & 114 & $1$ & 159 & 23 & 151 & $1$ & 156 & 105 &  &  &  &  \\
50 & $7$ & 74 & 6 & 71 & $6$ & 65 & 7 & 118 & $1$ & 43 & 81 & 151 & $1$ & 159 & 162 &  &  &  &  \\
\bottomrule\end{tabular*}\par\endgroup
\clearpage
\continuedcertificate{11}
\par\smallskip\noindent{\small\bfseries Special rows 0--104}\par\nobreak\smallskip
\begingroup\fontsize{8.6}{11.1}\selectfont\setlength{\tabcolsep}{1.4pt}\thinmuskip=1mu\relax
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrl@{\hspace{2em}}rrrl@{}}\toprule
$a$ & $i$ & $b$ & $(\ell,j,w)$ for each occurrence & $a$ & $i$ & $b$ & $(\ell,j,w)$ for each occurrence\\[-1pt]\cmidrule(lr){1-4}\cmidrule(lr){5-8}
0 & 1 & 0 & $(-2,3,3)\,(1,0,0)\,(1,2,502)$ & 53 & 2 & 0 & $(-2,4,533)\,(1,1,2997)\,(6,2,473)$ \\
1 & 1 & 0 & $(1,0,0)\,(1,2,361)\,(6,3,143)$ & 54 & 2 & 0 & $(-2,4,615)\,(1,1,3042)\,(6,3,391)$ \\
2 & 1 & 0 & $(1,0,0)\,(1,2,478)\,(6,4,26)$ & 55 & 2 & 0 & $(-2,4,339)\,(1,1,3164)\,(7,0,0)$ \\
3 & 1 & 0 & $(1,0,0)\,(1,2,502)\,(7,2,2)$ & 56 & 2 & 0 & $(-2,4,762)\,(1,1,2742)\,(7,1,499)$ \\
4 & 1 & 0 & $(1,0,0)\,(1,2,502)\,(7,3,2)$ & 57 & 2 & 0 & $(-2,4,589)\,(1,1,3164)\,(7,2,249)$ \\
5 & 1 & 0 & $(-2,3,143)\,(1,0,0)\,(2,3,361)$ & 58 & 2 & 0 & $(1,1,3164)\,(4,4,499)\,(7,2,339)$ \\
6 & 1 & 0 & $(-2,3,252)\,(-2,3,252)\,(1,0,0)$ & 59 & 2 & 0 & $(1,1,2872)\,(4,5,740)\,(6,3,391)$ \\
\bottomrule\end{tabular*}\par\endgroup
\clearpage
\continuedcertificate{11}
\par\smallskip\noindent{\small\bfseries Special rows 105--209}\par\nobreak\smallskip
\begingroup\fontsize{8.6}{11.1}\selectfont\setlength{\tabcolsep}{1.4pt}\thinmuskip=1mu\relax
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrl@{\hspace{2em}}rrrl@{}}\toprule
$a$ & $i$ & $b$ & $(\ell,j,w)$ for each occurrence & $a$ & $i$ & $b$ & $(\ell,j,w)$ for each occurrence\\[-1pt]\cmidrule(lr){1-4}\cmidrule(lr){5-8}
105 & 2 & 0 & $(-2,0,0)\,(-2,4,657)\,(4,4,847)$ & 158 & 3 & 0 & $(1,2,2652)\,(6,1,852)\,(7,1,499)$ \\
106 & 2 & 0 & $(-2,0,0)\,(-2,4,762)\,(5,1,742)$ & 159 & 3 & 0 & $(1,2,2844)\,(6,2,608)\,(6,2,608)$ \\
107 & 2 & 0 & $(-2,0,0)\,(-2,4,762)\,(5,2,742)$ & 160 & 3 & 0 & $(1,2,2991)\,(6,2,523)\,(7,1,499)$ \\
108 & 2 & 0 & $(-2,0,0)\,(-2,4,504)\,(6,0,0)$ & 161 & 3 & 0 & $(1,2,3004)\,(7,1,499)\,(7,1,499)$ \\
109 & 2 & 0 & $(-2,0,0)\,(-2,4,762)\,(6,1,742)$ & 162 & 3 & 0 & $(2,1,2550)\,(5,3,753)\,(6,2,700)$ \\
110 & 2 & 0 & $(1,1,2694)\,(1,3,654)\,(1,3,654)\,(8,1,0)$ & 163 & 3 & 0 & $(2,1,2638)\,(6,1,856)\,(6,2,509)$ \\
111 & 2 & 0 & $(-2,4,0)\,(1,1,3115)\,(1,3,889)\,(8,1,0)$ & 164 & 3 & 0 & $(2,1,2604)\,(6,2,700)\,(6,2,700)$ \\
\bottomrule\end{tabular*}\par\endgroup
\clearpage
\certificate{12}
\noindent{\small Check sums $(\Sigma_P,\Sigma_S,\Sigma_X)=(110680,46066,10)$.}\par
\par\smallskip\noindent{\small\bfseries Default prices}\par\nobreak\smallskip
\begingroup\fontsize{10}{13}\selectfont\setlength{\tabcolsep}{1.4pt}\thinmuskip=1mu\relax
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrrrr@{\hspace{2em}}rrrrrrr@{}}\toprule
$i$ & $\ell$ & $j=1$ & $j=2$ & $j=3$ & $j=4$ & $j=5$ & $i$ & $\ell$ & $j=1$ & $j=2$ & $j=3$ & $j=4$ & $j=5$\\[-1pt]\cmidrule(lr){1-7}\cmidrule(lr){8-14}
1 & $-2$ & 257 & 492 & 469 & 0 & 0 & 3 & $2$ & 2574 & 1009 & 1009 & 1009 & 1009 \\
1 & $1$ & 512 & 492 & 0 & 0 & 0 & 3 & $3$ & 1009 & 1009 & 1009 & 1009 & 1009 \\
1 & $2$ & 504 & 492 & 492 & 0 & 0 & 3 & $4$ & 1009 & 1009 & 1009 & 1009 & 0 \\
1 & $3$ & 257 & 257 & 257 & 257 & 0 & 3 & $5$ & 1009 & 1009 & 999 & 0 & 0 \\
1 & $4$ & 257 & 257 & 257 & 257 & 257 & 3 & $6$ & 1009 & 987 & 0 & 0 & 0 \\
1 & $5$ & 257 & 257 & 257 & 257 & 247 & 3 & $7$ & 964 & 0 & 0 & 0 & 0 \\
1 & $6$ & 257 & 257 & 257 & 247 & 0 & 4 & $-2$ & 0 & 2237 & 1133 & 0 & 0 \\
1 & $7$ & 257 & 257 & 12 & 0 & 0 & 4 & $1$ & 0 & 0 & 2237 & 1383 & 1383 \\
1 & $8$ & 247 & 0 & 0 & 0 & 0 & 4 & $2$ & 0 & 2237 & 1133 & 1133 & 1133 \\
2 & $-2$ & 1007 & 1007 & 762 & 762 & 0 & 4 & $3$ & 2237 & 1133 & 1133 & 1133 & 0 \\
2 & $1$ & 3494 & 1004 & 1007 & 0 & 0 & 4 & $4$ & 1133 & 1133 & 1133 & 0 & 0 \\
2 & $2$ & 1007 & 1007 & 762 & 762 & 0 & 4 & $5$ & 1133 & 1133 & 0 & 0 & 0 \\
2 & $3$ & 762 & 762 & 762 & 762 & 742 & 4 & $6$ & 1133 & 0 & 0 & 0 & 0 \\
2 & $4$ & 762 & 762 & 762 & 742 & 742 & 5 & $-2$ & 0 & 0 & 1501 & 0 & 0 \\
2 & $5$ & 762 & 762 & 742 & 742 & 0 & 5 & $1$ & 0 & 0 & 0 & 1501 & 1501 \\
2 & $6$ & 762 & 742 & 512 & 0 & 0 & 5 & $2$ & 0 & 0 & 1501 & 1501 & 0 \\
2 & $7$ & 742 & 497 & 0 & 0 & 0 & 5 & $3$ & 0 & 1501 & 1501 & 0 & 0 \\
2 & $8$ & 499 & 0 & 0 & 0 & 0 & 5 & $4$ & 1501 & 1501 & 0 & 0 & 0 \\
3 & $-2$ & 2529 & 1009 & 1009 & 1009 & 1009 & 5 & $5$ & 1501 & 0 & 0 & 0 & 0 \\
3 & $1$ & 0 & 2984 & 1009 & 1009 & 0 &  &  &  &  &  &  &  \\
\bottomrule\end{tabular*}\par\endgroup
\par\smallskip\noindent{\small\bfseries Special rows 0--16}\par\nobreak\smallskip
\begingroup\fontsize{9.5}{13}\selectfont\setlength{\tabcolsep}{1.4pt}\thinmuskip=1mu\relax
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrl@{\hspace{2em}}rrrl@{}}\toprule
$a$ & $i$ & $b$ & $(\ell,j,w)$ for each occurrence & $a$ & $i$ & $b$ & $(\ell,j,w)$ for each occurrence\\[-1pt]\cmidrule(lr){1-4}\cmidrule(lr){5-8}
0 & 1 & 0 & $(1,0,0)\,(1,2,504)\,(8,2,0)$ & 9 & 2 & 0 & $(1,1,3507)\,(7,2,497)\,(8,1,499)$ \\
1 & 1 & 0 & $(1,0,0)\,(1,2,504)\,(9,1,0)$ & 10 & 2 & 0 & $(1,1,3504)\,(8,0,0)\,(8,0,0)$ \\
2 & 1 & 0 & $(-2,3,469)\,(1,0,0)\,(7,3,34)$ & 11 & 2 & 0 & $(1,1,3507)\,(8,0,0)\,(8,1,497)$ \\
3 & 1 & 0 & $(1,0,0)\,(8,1,252)\,(8,1,252)$ & 12 & 2 & 0 & $(1,1,3504)\,(8,1,499)\,(8,1,499)$ \\
4 & 1 & 0 & $(1,0,0)\,(1,2,504)\,(8,2,0)\,(8,2,0)$ & 13 & 3 & 0 & $(-2,1,2517)\,(5,3,999)\,(7,1,987)$ \\
5 & 1 & 0 & $(-2,3,434)\,(1,0,0)\,(7,3,34)\,(7,3,34)$ & 14 & 3 & 0 & $(-2,1,2529)\,(6,2,987)\,(7,1,987)$ \\
6 & 1 & 1 & $(1,0,0)\,(1,2,504)\,(1,2,504)$ & 15 & 3 & 0 & $(-2,1,2529)\,(7,0,0)\,(7,1,974)$ \\
7 & 2 & 0 & $(1,1,3504)\,(7,2,502)\,(7,2,502)$ & 16 & 3 & 0 & $(-2,1,2529)\,(7,1,987)\,(7,1,987)$ \\
8 & 2 & 0 & $(1,1,3507)\,(7,2,497)\,(8,0,0)$ &  &  &  &  \\
\bottomrule\end{tabular*}\par\endgroup
\par\smallskip\noindent{\small\bfseries Directed deductions}\par\nobreak\smallskip
\begingroup\fontsize{10}{13}\selectfont\setlength{\tabcolsep}{1.4pt}\thinmuskip=1mu\relax
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrr@{\hspace{2em}}rrrr@{\hspace{2em}}rrrr@{}}\toprule
$a$ & $\ell$ & $c$ & $x$ & $a$ & $\ell$ & $c$ & $x$ & $a$ & $\ell$ & $c$ & $x$\\[-1pt]\cmidrule(lr){1-4}\cmidrule(lr){5-8}\cmidrule(lr){9-12}
6 & $1$ & 7 & 3 & 7 & $1$ & 6 & 5 & 7 & $7$ & 7 & 2 \\
\bottomrule\end{tabular*}\par\endgroup
\clearpage
\certificate{13}
\noindent{\small Check sums $(\Sigma_P,\Sigma_S,\Sigma_X)=(217497,732533,3927)$.}\par
\par\smallskip\noindent{\small\bfseries Default prices}\par\nobreak\smallskip
\begingroup\fontsize{9}{11.4}\selectfont\setlength{\tabcolsep}{1.4pt}\thinmuskip=1mu\relax
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrrrrr@{\hspace{2em}}rrrrrrrr@{}}\toprule
$i$ & $\ell$ & $j=1$ & $j=2$ & $j=3$ & $j=4$ & $j=5$ & $j=6$ & $i$ & $\ell$ & $j=1$ & $j=2$ & $j=3$ & $j=4$ & $j=5$ & $j=6$\\[-1pt]\cmidrule(lr){1-8}\cmidrule(lr){9-16}
1 & $-2$ & 499 & 499 & 4 & 0 & 0 & 0 & 3 & $7$ & 1014 & 914 & 744 & 0 & 0 & 0 \\
1 & $1$ & 669 & 334 & 0 & 0 & 0 & 0 & 3 & $8$ & 749 & 494 & 0 & 0 & 0 & 0 \\
1 & $2$ & 499 & 499 & 299 & 0 & 0 & 0 & 3 & $9$ & 499 & 0 & 0 & 0 & 0 & 0 \\
1 & $3$ & 499 & 499 & 499 & 424 & 0 & 0 & 4 & $-2$ & 0 & 2742 & 1334 & 1334 & 1334 & 1334 \\
1 & $4$ & 499 & 499 & 499 & 499 & 499 & 0 & 4 & $1$ & 0 & 0 & 3149 & 1334 & 1334 & 0 \\
1 & $5$ & 499 & 499 & 499 & 499 & 499 & 499 & 4 & $2$ & 0 & 3149 & 1334 & 1334 & 1334 & 1334 \\
1 & $6$ & 499 & 499 & 499 & 499 & 499 & 169 & 4 & $3$ & 3074 & 1334 & 1334 & 1334 & 1334 & 1334 \\
\bottomrule\end{tabular*}\par\endgroup
\par\smallskip\noindent{\small\bfseries Directed deductions}\par\nobreak\smallskip
\begingroup\fontsize{9}{11.4}\selectfont\setlength{\tabcolsep}{1.4pt}\thinmuskip=1mu\relax
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrr@{\hspace{2em}}rrrr@{\hspace{2em}}rrrr@{\hspace{2em}}rrrr@{\hspace{2em}}rrrr@{}}\toprule
$a$ & $\ell$ & $c$ & $x$ & $a$ & $\ell$ & $c$ & $x$ & $a$ & $\ell$ & $c$ & $x$ & $a$ & $\ell$ & $c$ & $x$ & $a$ & $\ell$ & $c$ & $x$\\[-1pt]\cmidrule(lr){1-4}\cmidrule(lr){5-8}\cmidrule(lr){9-12}\cmidrule(lr){13-16}\cmidrule(lr){17-20}
0 & $-2$ & 178 & 58 & 44 & $1$ & 155 & 70 & 60 & $8$ & 157 & 89 & 110 & $1$ & 157 & 8 & 149 & $1$ & 153 & 26 \\
0 & $1$ & 149 & 58 & 44 & $1$ & 157 & 97 & 64 & $1$ & 37 & 5 & 110 & $8$ & 181 & 8 & 149 & $1$ & 154 & 46 \\
15 & $-2$ & 178 & 38 & 44 & $9$ & 61 & 39 & 64 & $8$ & 64 & 2 & 110 & $8$ & 186 & 8 & 149 & $1$ & 157 & 63 \\
37 & $1$ & 41 & 3 & 44 & $9$ & 68 & 60 & 65 & $1$ & 37 & 128 & 110 & $9$ & 72 & 8 & 149 & $1$ & 158 & 233 \\
37 & $1$ & 64 & 3 & 44 & $9$ & 72 & 70 & 65 & $8$ & 64 & 26 & 110 & $9$ & 78 & 8 & 157 & $1$ & 41 & 31 \\
37 & $1$ & 65 & 3 & 44 & $9$ & 78 & 70 & 65 & $8$ & 65 & 24 & 114 & $1$ & 37 & 61 & 157 & $1$ & 44 & 105 \\
41 & $1$ & 0 & 36 & 46 & $-2$ & 197 & 48 & 65 & $8$ & 157 & 73 & 114 & $1$ & 153 & 26 & 157 & $1$ & 114 & 105 \\
41 & $1$ & 37 & 38 & 46 & $-2$ & 201 & 108 & 69 & $1$ & 37 & 168 & 114 & $1$ & 157 & 26 & 157 & $1$ & 149 & 68 \\
41 & $1$ & 157 & 72 & 46 & $1$ & 0 & 43 & 69 & $8$ & 151 & 1 & 114 & $9$ & 68 & 20 & 157 & $8$ & 65 & 53 \\
41 & $8$ & 181 & 36 & 46 & $1$ & 37 & 48 & 69 & $8$ & 153 & 23 & 114 & $9$ & 72 & 30 & 157 & $8$ & 69 & 68 \\
41 & $8$ & 186 & 36 & 58 & $1$ & 37 & 71 & 69 & $8$ & 155 & 1 & 114 & $9$ & 78 & 30 & 157 & $8$ & 72 & 66 \\
44 & $1$ & 37 & 168 & 58 & $8$ & 157 & 71 & 69 & $8$ & 157 & 83 & 149 & $1$ & 0 & 105 & 158 & $1$ & 149 & 38 \\
44 & $1$ & 151 & 70 & 60 & $1$ & 37 & 121 & 69 & $8$ & 158 & 61 & 149 & $1$ & 15 & 118 & 158 & $8$ & 65 & 36 \\
44 & $1$ & 153 & 97 & 60 & $7$ & 201 & 31 & 110 & $1$ & 37 & 18 & 149 & $1$ & 37 & 168 &  &  &  &  \\
\bottomrule\end{tabular*}\par\endgroup
\clearpage
\continuedcertificate{13}
\par\smallskip\noindent{\small\bfseries Special rows 0--102}\par\nobreak\smallskip
\begingroup\fontsize{8.6}{11.1}\selectfont\setlength{\tabcolsep}{1.4pt}\thinmuskip=1mu\relax
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrl@{\hspace{2em}}rrrl@{}}\toprule
$a$ & $i$ & $b$ & $(\ell,j,w)$ for each occurrence & $a$ & $i$ & $b$ & $(\ell,j,w)$ for each occurrence\\[-1pt]\cmidrule(lr){1-4}\cmidrule(lr){5-8}
0 & 1 & 0 & $(-2,3,64)\,(1,0,0)\,(1,2,499)$ & 52 & 2 & 0 & $(-2,4,589)\,(1,1,4164)\,(9,2,249)$ \\
1 & 1 & 0 & $(1,0,0)\,(1,2,504)\,(8,4,0)$ & 53 & 2 & 0 & $(1,1,3806)\,(6,4,849)\,(9,2,348)$ \\
2 & 1 & 0 & $(1,0,0)\,(1,2,504)\,(9,2,0)$ & 54 & 2 & 0 & $(1,1,3994)\,(6,5,739)\,(8,3,269)$ \\
3 & 1 & 0 & $(1,0,0)\,(1,2,504)\,(9,3,0)$ & 55 & 2 & 0 & $(1,1,4164)\,(6,5,491)\,(9,2,348)$ \\
4 & 1 & 0 & $(-2,3,254)\,(1,0,0)\,(2,3,249)$ & 56 & 2 & 0 & $(1,1,3902)\,(7,2,749)\,(8,3,352)$ \\
5 & 1 & 0 & $(-2,3,252)\,(-2,3,252)\,(1,0,0)$ & 57 & 2 & 0 & $(1,1,4164)\,(7,2,491)\,(9,2,348)$ \\
6 & 1 & 0 & $(-2,3,79)\,(1,0,0)\,(3,4,424)$ & 58 & 2 & 0 & $(1,1,4067)\,(7,3,584)\,(8,3,424)$ \\
\bottomrule\end{tabular*}\par\endgroup
\clearpage
\continuedcertificate{13}
\par\smallskip\noindent{\small\bfseries Special rows 103--204}\par\nobreak\smallskip
\begingroup\fontsize{8.6}{11.1}\selectfont\setlength{\tabcolsep}{1.4pt}\thinmuskip=1mu\relax
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrl@{\hspace{2em}}rrrl@{}}\toprule
$a$ & $i$ & $b$ & $(\ell,j,w)$ for each occurrence & $a$ & $i$ & $b$ & $(\ell,j,w)$ for each occurrence\\[-1pt]\cmidrule(lr){1-4}\cmidrule(lr){5-8}
103 & 2 & 0 & $(-2,0,0)\,(-2,4,504)\,(8,0,0)$ & 154 & 3 & 0 & $(1,2,3759)\,(7,3,744)\,(9,1,499)$ \\
104 & 2 & 0 & $(-2,0,0)\,(-2,4,757)\,(8,1,747)$ & 155 & 3 & 0 & $(1,2,3712)\,(8,1,794)\,(8,2,497)$ \\
105 & 2 & 0 & $(1,1,3694)\,(1,3,654)\,(1,3,654)\,(10,1,0)$ & 156 & 3 & 0 & $(1,2,3712)\,(8,1,794)\,(9,1,497)$ \\
106 & 2 & 0 & $(-2,4,484)\,(1,1,3784)\,(1,3,654)\,(9,2,79)$ & 157 & 3 & 0 & $(1,2,3844)\,(8,2,647)\,(8,2,647)$ \\
107 & 2 & 0 & $(-2,4,677)\,(1,1,4164)\,(1,3,162)\,(10,1,0)$ & 158 & 3 & 0 & $(1,2,3984)\,(8,2,557)\,(9,1,499)$ \\
108 & 2 & 0 & $(1,1,4164)\,(1,3,364)\,(8,2,474)\,(10,1,0)$ & 159 & 3 & 0 & $(1,2,4004)\,(9,1,499)\,(9,1,499)$ \\
109 & 2 & 0 & $(1,1,3859)\,(1,3,654)\,(8,3,244)\,(8,3,244)$ & 160 & 3 & 0 & $(2,1,3699)\,(7,3,587)\,(8,2,717)$ \\
\bottomrule\end{tabular*}\par\endgroup
\clearpage
\certificate{14}
\noindent{\small Check sums $(\Sigma_P,\Sigma_S,\Sigma_X)=(205033,56067,10)$.}\par
\par\smallskip\noindent{\small\bfseries Default prices}\par\nobreak\smallskip
\begingroup\fontsize{9.5}{11.6}\selectfont\setlength{\tabcolsep}{1.4pt}\thinmuskip=1mu\relax
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrrrrrr@{\hspace{2em}}rrrrrrrr@{}}\toprule
$i$ & $\ell$ & $j=1$ & $j=2$ & $j=3$ & $j=4$ & $j=5$ & $j=6$ & $i$ & $\ell$ & $j=1$ & $j=2$ & $j=3$ & $j=4$ & $j=5$ & $j=6$\\[-1pt]\cmidrule(lr){1-8}\cmidrule(lr){9-16}
1 & $-2$ & 257 & 492 & 469 & 0 & 0 & 0 & 3 & $6$ & 1009 & 1009 & 1009 & 1009 & 0 & 0 \\
1 & $1$ & 512 & 492 & 0 & 0 & 0 & 0 & 3 & $7$ & 1009 & 1009 & 999 & 0 & 0 & 0 \\
1 & $2$ & 504 & 492 & 492 & 0 & 0 & 0 & 3 & $8$ & 1009 & 987 & 0 & 0 & 0 & 0 \\
1 & $3$ & 257 & 257 & 257 & 257 & 0 & 0 & 3 & $9$ & 964 & 0 & 0 & 0 & 0 & 0 \\
1 & $4$ & 257 & 257 & 257 & 257 & 257 & 0 & 4 & $-2$ & 0 & 3237 & 1133 & 1133 & 1133 & 1133 \\
1 & $5$ & 257 & 257 & 257 & 257 & 257 & 257 & 4 & $1$ & 0 & 0 & 3737 & 1133 & 1133 & 0 \\
1 & $6$ & 257 & 257 & 257 & 257 & 257 & 247 & 4 & $2$ & 0 & 3237 & 1133 & 1133 & 1133 & 1133 \\
\bottomrule\end{tabular*}\par\endgroup
\par\smallskip\noindent{\small\bfseries Special rows 0--16}\par\nobreak\smallskip
\begingroup\fontsize{9.5}{12}\selectfont\setlength{\tabcolsep}{1.4pt}\thinmuskip=1mu\relax
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrl@{\hspace{2em}}rrrl@{}}\toprule
$a$ & $i$ & $b$ & $(\ell,j,w)$ for each occurrence & $a$ & $i$ & $b$ & $(\ell,j,w)$ for each occurrence\\[-1pt]\cmidrule(lr){1-4}\cmidrule(lr){5-8}
0 & 1 & 0 & $(1,0,0)\,(1,2,504)\,(10,2,0)$ & 9 & 2 & 0 & $(1,1,4507)\,(9,2,497)\,(10,1,499)$ \\
1 & 1 & 0 & $(1,0,0)\,(1,2,504)\,(11,1,0)$ & 10 & 2 & 0 & $(1,1,4504)\,(10,0,0)\,(10,0,0)$ \\
2 & 1 & 0 & $(-2,3,469)\,(1,0,0)\,(9,3,34)$ & 11 & 2 & 0 & $(1,1,4507)\,(10,0,0)\,(10,1,497)$ \\
3 & 1 & 0 & $(1,0,0)\,(10,1,252)\,(10,1,252)$ & 12 & 2 & 0 & $(1,1,4504)\,(10,1,499)\,(10,1,499)$ \\
4 & 1 & 0 & $(1,0,0)\,(1,2,504)\,(10,2,0)\,(10,2,0)$ & 13 & 3 & 0 & $(-2,1,3517)\,(7,3,999)\,(9,1,987)$ \\
5 & 1 & 0 & $(-2,3,434)\,(1,0,0)\,(9,3,34)\,(9,3,34)$ & 14 & 3 & 0 & $(-2,1,3529)\,(8,2,987)\,(9,1,987)$ \\
6 & 1 & 1 & $(1,0,0)\,(1,2,504)\,(1,2,504)$ & 15 & 3 & 0 & $(-2,1,3517)\,(9,0,0)\,(9,1,987)$ \\
7 & 2 & 0 & $(1,1,4504)\,(9,2,502)\,(9,2,502)$ & 16 & 3 & 0 & $(-2,1,3529)\,(9,1,987)\,(9,1,987)$ \\
8 & 2 & 0 & $(1,1,4507)\,(9,2,497)\,(10,0,0)$ &  &  &  &  \\
\bottomrule\end{tabular*}\par\endgroup
\par\smallskip\noindent{\small\bfseries Directed deductions}\par\nobreak\smallskip
\begingroup\fontsize{9.5}{11.6}\selectfont\setlength{\tabcolsep}{1.4pt}\thinmuskip=1mu\relax
\noindent\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}rrrr@{\hspace{2em}}rrrr@{\hspace{2em}}rrrr@{}}\toprule
$a$ & $\ell$ & $c$ & $x$ & $a$ & $\ell$ & $c$ & $x$ & $a$ & $\ell$ & $c$ & $x$\\[-1pt]\cmidrule(lr){1-4}\cmidrule(lr){5-8}\cmidrule(lr){9-12}
6 & $1$ & 7 & 2 & 7 & $1$ & 6 & 6 & 7 & $9$ & 7 & 2 \\
\bottomrule\end{tabular*}\par\endgroup
\clearpage
\section*{Data availability}
\ref{app:tables} contains all input data for the finite verification, including the seven price tables and their check sums. \ref{app:alg} specifies the verification in full. No external graph database, optimisation software or source file is required to reconstruct the computation.

\section*{Use of artificial intelligence}
I used OpenAI's Codex to help develop and refine mathematical arguments, make intermediate proof steps explicit, draft the verification pseudocode, implement the verification procedures and cross-check the integer certificates. I also used it to prepare the English text and \LaTeX{} source from a Chinese manuscript and to check references. Section~\ref{sec:verify} describes the computational checks.

\end{document}